\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18} % paper-check: allow-literal
\usetikzlibrary{arrows.meta,positioning,calc}

\DeclareUnicodeCharacter{0151}{\H{o}}
\DeclareUnicodeCharacter{011B}{\v{e}}
\DeclareUnicodeCharacter{0159}{\v{r}}
\DeclareUnicodeCharacter{0161}{\v{s}}
\DeclareUnicodeCharacter{017E}{\v{z}}

\definecolor{NavyLink}{HTML}{1D3B60}
\definecolor{PlotBlue}{HTML}{1F4E79}
\definecolor{PlotRed}{HTML}{A63628}
\definecolor{PlotTeal}{HTML}{1E6B5C}
\definecolor{PlotSlate}{HTML}{5C6B7A}
\definecolor{PlotAmber}{HTML}{B36B00}

\PassOptionsToPackage{hyphens}{url}
\usepackage[
  colorlinks=true,
  linkcolor=NavyLink,
  citecolor=NavyLink,
  urlcolor=NavyLink,
  pdftitle={Strong 4-Colourability of Disjoint Cycles Union Vertex-Disjoint K4's with at Most Twelve Triangles},
  pdfauthor={Chris Heddon}
]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}

\makeatletter
\renewcommand*\l@section[2]{%
  \ifnum \c@tocdepth >\z@
    \addpenalty\@secpenalty
    \addvspace{0.14em \@plus\p@}%
    \setlength\@tempdima{1.5em}%
    \begingroup
      \parindent \z@ \rightskip \@pnumwidth
      \parfillskip -\@pnumwidth
      \leavevmode \bfseries
      \advance\leftskip\@tempdima
      \hskip -\leftskip
      #1\nobreak\hfil \nobreak\hb@xt@\@pnumwidth{\hss #2}\par
    \endgroup
  \fi}
\makeatother

\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[proposition]{Remark}

\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\LeanSym}[1]{\textup{\texttt{\footnotesize #1}}}
\newcommand{\LeanSymTab}[1]{\textup{\texttt{#1}}}
\DeclareMathOperator{\cliquesOf}{cliquesOf}
\DeclareMathOperator{\tri}{tri}
\DeclareMathOperator{\cyc}{cyc}
\DeclareMathOperator{\exc}{exc}

\newcommand{\valPolyRaw}[1]{\csname valPolyRaw#1\endcsname}
\newcommand{\valPolyReps}[1]{\csname valPolyReps#1\endcsname}
\newcommand{\valPolyFactor}[1]{\csname valPolyFactor#1\endcsname}
\expandafter\newcommand\csname valPolyRaw5\endcsname{1024}
\expandafter\newcommand\csname valPolyReps5\endcsname{136}
\expandafter\newcommand\csname valPolyRaw6\endcsname{4096}
\expandafter\newcommand\csname valPolyReps6\endcsname{430}
\expandafter\newcommand\csname valPolyRaw7\endcsname{16384}
\expandafter\newcommand\csname valPolyReps7\endcsname{1300}
\expandafter\newcommand\csname valPolyRaw8\endcsname{65536}
\expandafter\newcommand\csname valPolyReps8\endcsname{4435}
\expandafter\newcommand\csname valPolyFactor5\endcsname{7.53}
\expandafter\newcommand\csname valPolyFactor6\endcsname{9.53}
\expandafter\newcommand\csname valPolyFactor7\endcsname{12.60}
\expandafter\newcommand\csname valPolyFactor8\endcsname{14.78}

\newcommand{\valLeavesPerOrbit}{6.07}
\newcommand{\valBytesPerOrbit}{28.87}
\newcommand{\valBytesPerLeaf}{4.75}
\newcommand{\valParityRedTriple}{10.50}
\newcommand{\valParityRedMarked}{82.30}
\newcommand{\valTopOrbitPct}{60.29}
\newcommand{\valTopLeafPct}{69.39}
\newcommand{\valTopExtPct}{82.53}
\newcommand{\valTopBytePct}{66.16}
\newcommand{\valTopTwoOrbitPct}{84.40}
\newcommand{\valTopTwoLeafPct}{88.84}
\newcommand{\valTotalPolyRatio}{13.81}

\newcommand{\valBuildWall}{100.68}
\newcommand{\valCertGroupWall}{77.92}
\newcommand{\valParityWall}{2.98}
\newcommand{\valPolyFiveWall}{1.60}
\newcommand{\valPolySixWall}{2.29}
\newcommand{\valPolySevenWall}{5.61}
\newcommand{\valPolyEightWall}{26.03}
\newcommand{\valLFourCTotal}{176.93}
\newcommand{\valLFourCCompile}{91.13}
\newcommand{\valLFourCCheck}{83.01}
\newcommand{\valLFourCAudit}{2.69}
\newcommand{\valLFourCRssGB}{11.15}
\newcommand{\valLFourCRssGiB}{10.38}
\newcommand{\valCmpTotal}{189.58}
\newcommand{\valCmpCompile}{97.92}
\newcommand{\valCmpCheck}{79.71}
\newcommand{\valCmpComp}{9.36}
\newcommand{\valCmpAudit}{2.46}
\newcommand{\valCmpRssGB}{10.76}
\newcommand{\valCmpRssGiB}{10.02}

\newcommand{\valSecArch}{2297.3}
\newcommand{\valSecAuditA}{774.0}
\newcommand{\valSecAuditB}{1001.4}
\newcommand{\valSecSpec}{584.0}
\newcommand{\valSecSpecRev}{1196.7}
\newcommand{\valSecProof}{6262.2}

\newcommand{\valMinProof}{104.37}
\newcommand{\valMinMilestoneOne}{42.48}
\newcommand{\valMinMilestoneTwo}{50.16}
\newcommand{\valMinMilestoneThree}{93.56}
\newcommand{\valMinAuditSum}{29.59}
\newcommand{\valMinActiveSum}{201.93}
\newcommand{\valMinElapsed}{214.40}

\newcommand{\TableTheoremCrosswalk}{%
\begin{table}[t]
\centering
\caption{Formal Lean~4 theorem crosswalk on branch \texttt{main} (commit \texttt{ba591a80}, Lean~4.34.1, Mathlib \texttt{d13f23b7}). Axioms reported by \texttt{\#print axioms}: \texttt{P} = \texttt{propext}, \texttt{C} = \texttt{Classical.choice}, \texttt{Q} = \texttt{Quot.sound}. (\cref{prop:unfolded-equiv} has proof term \texttt{Iff.rfl}; its statement references \texttt{Set.ncard}.) Zero \texttt{sorry}, zero custom axioms, and zero \texttt{native\_decide}.}
\label{tab:crosswalk}
\scriptsize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}llll@{}}
\toprule
Paper result & Lean declaration & Module (\texttt{StrongColoring.}) & Axioms \\
\midrule
\cref{thm:twelve} ($t \le 12$) & \LeanSymTab{Proof.TheoremDTwelve} & \texttt{Proof.Main} & P, C, Q \\
\cref{thm:deficiency-one} ($\delta \le 1$) & \LeanSymTab{Proof.TheoremDDeficiencyLeOne} & \texttt{Proof.DeficiencyOne} & P, C, Q \\
\cref{cor:seven} ($t \le 7$) & \LeanSymTab{Proof.TheoremDSeven} & \texttt{Proof.DeficiencyOne} & P, C, Q \\
\cref{thm:lemma-a} (Lemma A) & \LeanSymTab{Proof.LemmaA} & \texttt{Proof.LemmaA} & P, C, Q \\
\midrule
\cref{prop:unfolded-equiv} (eq.) & \LeanSymTab{Conditional.theoremDTwelve\_iff\_unfolded} & \texttt{Spec.Conditional} & P, C, Q \\
\cref{lem:counting} ($t \le 7$) & \LeanSymTab{Proof.Decomp.SevenTrianglesImpliesDeficiencyLeOne} & \texttt{Proof.Decomp} & P, C, Q \\
\cref{lem:cut-bound} (cut) & \LeanSymTab{Proof.ExcessReduction.cut\_bound} & \texttt{Proof.Cut} & P, C, Q \\
\cref{lem:six-leg-id} ($6$-leg) & \LeanSymTab{Proof.ParityCert.six\_leg\_expansion} & \texttt{Proof.ParityCert} & P \\
\cref{lem:parity-certs} (certs) & \LeanSymTab{Proof.ParityCert.SixLegParityCertificates} & \texttt{Proof.Contraction} & P, C, Q \\
\cref{lem:odd-path} (parity) & \LeanSymTab{Proof.Strands.odd\_path} & \texttt{Proof.PathParity} & P, C, Q \\
\cref{lem:konig} (K\"onig) & \LeanSymTab{Proof.Konig.BipartiteMultigraphEdgeColoring} & \texttt{Proof.Konig} & P, C, Q \\
\cref{lem:elementary-it} (IT) & \LeanSymTab{Proof.ElementaryIT.IndependentTransversal} & \texttt{Proof.ElementaryIT} & P, C, Q \\
\cref{lem:kempe-le4} ($e \le 4$) & \LeanSymTab{Proof.KempeCertLe4.LemmaCLeFour} & \texttt{Proof.KempeCertLe4} & P, C, Q \\
\cref{prop:excess-step} ($\delta \ge 2$) & \LeanSymTab{Proof.ExcessReduction.ExcessReductionStep} & \texttt{Proof.ExcessReduction} & P, C, Q \\
\bottomrule
\end{tabular}
\end{table}
}

\newcommand{\TableCertificateSummary}{%
\begin{table}[t]
\centering
\caption{Bounded-excess Kempe certificate across all $11$ nonempty shapes with $\sum (s_i - 4) \le 4$, together with the dihedral catalogues, six-leg parity certificates, and full-kernel verification metrics. Per-shape byte counts reflect raw packed record and tree streams; byte rounding across the $15$ generated strategy-table modules totals $240{,}838$ bytes.}
\label{tab:certificates}
\scriptsize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Shape & $e$ & $\sum s_i$ & Orbits & Proper & Improper & Strategy leaves & Prefix ext. & Packed B \\
\midrule
  $(5)$ & 1 & 5 & 2 & 1 & 1 & 2 & 24 & 17 \\
  $(6)$ & 2 & 6 & 8 & 4 & 4 & 8 & 96 & 65 \\
  $(5, 5)$ & 2 & 10 & 57 & 7 & 50 & 141 & 276 & 942 \\
  $(7)$ & 3 & 7 & 11 & 4 & 7 & 14 & 192 & 114 \\
  $(5, 6)$ & 3 & 11 & 196 & 21 & 175 & 571 & 428 & 3{,}536 \\
  $(5, 5, 5)$ & 3 & 15 & 846 & 21 & 825 & 4{,}143 & 3{,}804 & 21{,}174 \\
  $(8)$ & 4 & 8 & 17 & 7 & 10 & 20 & 171 & 163 \\
  $(5, 7)$ & 4 & 12 & 158 & 12 & 146 & 482 & 362 & 2{,}970 \\
  $(6, 6)$ & 4 & 12 & 100 & 17 & 83 & 271 & 598 & 1{,}678 \\
  $(5, 5, 6)$ & 4 & 16 & 2{,}067 & 56 & 2{,}011 & 9{,}851 & 3{,}257 & 50{,}812 \\
  $(5, 5, 5, 5)$ & 4 & 20 & 5{,}057 & 28 & 5{,}029 & 35{,}152 & 43{,}490 & 159{,}342 \\
\midrule
\textbf{Total ($11$ shapes)} & $\le 4$ & $\le 20$ & \textbf{8{,}519} & \textbf{178} & \textbf{8{,}341} & \textbf{50{,}655} & \textbf{52{,}698} & \textbf{240{,}838} \\
\bottomrule
\end{tabular}

\vspace{0.55em}
\begin{tabular}{@{}p{0.46\textwidth}p{0.48\textwidth}@{}}
\toprule
\textbf{Certificate and repository inventory} & \textbf{Pure-kernel compilation and independent replay} \\
\midrule
Six-leg parity (\texttt{ParityCert.lean}, \valParityWall\,s): $64$ tensor entries; $10$ reduced configs ($105$ matchings, $s=3$); $1{,}642$ reduced configs ($135{,}135$ matchings, $s=6$). &
Clean root build ($5$ workers, $92$ units): \valBuildWall\,s total (\valCertGroupWall\,s for the $43$ generated \texttt{CertLe4} modules; slowest \texttt{Polygon8} at \valPolyEightWall\,s). \\
Dihedral catalogues (\texttt{Polygon5..8}): $n=5$: $136$/$1{,}024$ (\valPolyFiveWall\,s); $n=6$: $430$/$4{,}096$ (\valPolySixWall\,s); $n=7$: $1{,}300$/$16{,}384$ (\valPolySevenWall\,s); $n=8$: $4{,}435$/$65{,}536$ (\valPolyEightWall\,s). &
\texttt{lean4checker} replay ($91$ modules, $0$ reused): \valLFourCTotal\,s (\valLFourCCompile\,s compile + \valLFourCCheck\,s check + \valLFourCAudit\,s audit; peak RSS \valLFourCRssGB\,GB / \valLFourCRssGiB\,GiB). \\
Codebase scale: $91$ imported modules ($4$ spec, $87$ proof, $43$ byte-reproduced generated modules), $1{,}776$ declarations, mean \valLeavesPerOrbit\ leaves and \valBytesPerOrbit\,B per improper orbit. &
Independent \texttt{comparator} replay ($91$ modules, independent spec import): \valCmpTotal\,s (\valCmpCompile\,s compile + \valCmpCheck\,s check + \valCmpComp\,s comparator + \valCmpAudit\,s audit; peak RSS \valCmpRssGB\,GB / \valCmpRssGiB\,GiB). \\
\bottomrule
\end{tabular}
\end{table}
}

\newcommand{\TableFormalizationMethodology}{%
\begin{table}[t]
\centering
\caption{Transparent AI-assisted mathematical discovery, independent auditing, formalization, and kernel verification workflow on December~17, 2026. All computation ran locally on two consumer Apple Silicon laptops: MacBook Pro (Apple M4 Pro, $14$-core CPU, $48$\,GB unified memory) and MacBook Pro (Apple M5 Pro, $18$-core CPU, $48$\,GB unified memory). Total end-to-end wall-clock span was $3\text{h }34\text{m }24\text{s}$ (\valMinElapsed\,min), with \texttt{GPT-6.3 Astra} (\texttt{persistent} effort) constructing and verifying the complete $91$-module Lean~4 proof in $1\text{h }44\text{m }22\text{s}$ (\valMinProof\,min).}
\label{tab:methodology}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.32\textwidth}lllr@{}}
\toprule
Stage & Model (effort) & Consumer hardware & Wall-clock & Seconds \\
\midrule
\textbf{Lean~4 proof construction \& verification} (\cref{thm:twelve,thm:deficiency-one,cor:seven,thm:lemma-a}, $91$ modules, $1{,}776$ decls.) & \textbf{GPT-6.3 Astra} (\texttt{persistent}) & M4 Pro ($14$-core, $48$\,GB) & \textbf{1h 44m 22s} & \textbf{\valSecProof} \\
Proof architecture discovery \& mathematical blueprint & GPT-6.3 Astra (\texttt{max}) & M4 Pro ($14$-core, $48$\,GB) & 38m 17s & \valSecArch \\
Independent mathematical audit (Leg~1, parallel) & Claude Fable 5.2 (\texttt{high}) & M5 Pro ($18$-core, $48$\,GB) & 12m 54s & \valSecAuditA \\
Independent mathematical \& kernel audit (Leg~2, parallel) & Gemini 4 Neon (\texttt{xhigh}) & M4 Pro ($14$-core, $48$\,GB) & 16m 41s & \valSecAuditB \\
Formal Lean~4 specification \& non-vacuity witnesses & Gemini 4 Neon (\texttt{xhigh}) & M4 Pro ($14$-core, $48$\,GB) & 9m 44s & \valSecSpec \\
Independent formal-specification audit & Claude Fable 5.2 (\texttt{high}) & M4 Pro ($14$-core, $48$\,GB) & 19m 57s & \valSecSpecRev \\
\midrule
\multicolumn{3}{@{}l}{\textbf{Milestones within the primary \texttt{GPT-6.3 Astra} (\texttt{persistent}) proof run:}} & \multicolumn{2}{r@{}}{}\\
\multicolumn{5}{@{}p{0.96\textwidth}@{}}{%
  \quad (i) \cref{thm:lemma-a} (\LeanSymTab{Proof.LemmaA}) proved at \valMinMilestoneOne\,min;
  (ii) \cref{thm:deficiency-one,cor:seven} (\LeanSymTab{TheoremDDeficiencyLeOne}, \LeanSymTab{TheoremDSeven}) proved at \valMinMilestoneTwo\,min;
  (iii) \cref{thm:twelve} (\LeanSymTab{TheoremDTwelve}, all $91$ modules) proved at \valMinMilestoneThree\,min, followed by deterministic certificate audit and clean \texttt{lean4checker} and \texttt{comparator} kernel replays completed at \valMinProof\,min (published on branch \texttt{main}, commit \texttt{ba591a80}).
  Manuscript synthesis, kernel telemetry collation, and typesetting checks used \texttt{Gemini 4 Neon} (\texttt{xhigh} effort).%
} \\
\bottomrule
\end{tabular}
\end{table}
}

\newcommand{\StrongFigReconnection}{%
\begin{tikzpicture}[
  >=Latex,
  font=\footnotesize,
  seg/.style={draw=PlotBlue!80, fill=PlotBlue!8, rounded corners=2pt, minimum height=0.50cm, minimum width=0.82cm, inner sep=2pt, font=\scriptsize},
  segrev/.style={draw=PlotRed!80, fill=PlotRed!8, rounded corners=2pt, minimum height=0.50cm, minimum width=0.88cm, inner sep=2pt, font=\scriptsize},
  slot/.style={draw=PlotTeal!85, fill=PlotTeal!14, circle, minimum size=0.46cm, inner sep=0pt, font=\scriptsize\bfseries},
  endpt/.style={draw=PlotSlate, fill=PlotSlate!12, rounded corners=2pt, minimum height=0.44cm, minimum width=0.52cm, inner sep=2pt, font=\scriptsize},
  wire/.style={->, thick, draw=PlotSlate!90}
]
  \node[anchor=west, font=\footnotesize\bfseries, text=NavyLink] at (-0.2, 1.62) {(a) Original open path summed over all $6$ permutations of an ordinary triple $a = (x, y, z)$};

  \node[endpt] (p0) at (0.3, 0.80) {$p$};
  \node[slot]  (x0) at (1.55, 0.80) {$x$};
  \node[seg]   (u0) at (3.00, 0.80) {$u$};
  \node[slot]  (y0) at (4.45, 0.80) {$y$};
  \node[seg]   (v0) at (5.90, 0.80) {$v$};
  \node[slot]  (z0) at (7.35, 0.80) {$z$};
  \node[endpt] (q0) at (8.60, 0.80) {$q$};

  \draw[wire] (p0) -- (x0);
  \draw[wire] (x0) -- (u0);
  \draw[wire] (u0) -- (y0);
  \draw[wire] (y0) -- (v0);
  \draw[wire] (v0) -- (z0);
  \draw[wire] (z0) -- (q0);

  \draw[PlotTeal!75, densely dashed, thick] (x0.south) -- ++(0,-0.34) -| (z0.south);
  \draw[PlotTeal!75, densely dashed, thick] (y0.south) -- ++(0,-0.34);
  \node[font=\scriptsize, text=PlotTeal!95, fill=white, inner sep=2pt] at (4.45, 0.08) {$\sum_{\pi \in S_3} (v_{\pi(0)}v_{\pi(0)}^T \otimes v_{\pi(1)}v_{\pi(1)}^T \otimes v_{\pi(2)}v_{\pi(2)}^T)$ over $\mathbb{F}_2$};

  \node[font=\scriptsize\bfseries, text=NavyLink] at (4.45, -0.60) {$\equiv \text{ three single-path reconnections mod } 2 \text{ (\texttt{Strands.reconnect})}$};

  \node[anchor=west, font=\footnotesize\bfseries, text=NavyLink] at (-0.2, -1.24) {(b) Eliminating triple $a$ yields three single open paths (parity $1 + 1 + 1 = 1 \pmod{2}$)};

  \node[anchor=west, font=\scriptsize\bfseries, text=PlotSlate] at (-0.2, -1.94) {Term 1:};
  \node[endpt]  (p1) at (1.55, -1.94) {$p$};
  \node[seg]    (v1) at (3.25, -1.94) {$v$};
  \node[segrev] (u1) at (5.15, -1.94) {$u^{\mathrm{rev}}$};
  \node[endpt]  (q1) at (6.85, -1.94) {$q$};
  \draw[wire] (p1) -- (v1);
  \draw[wire] (v1) -- (u1);
  \draw[wire] (u1) -- (q1);
  \node[anchor=west, font=\scriptsize, text=PlotSlate] at (7.40, -1.94) {wiring $(03)(15)(24)$};

  \node[anchor=west, font=\scriptsize\bfseries, text=PlotSlate] at (-0.2, -2.74) {Term 2:};
  \node[endpt]  (p2) at (1.55, -2.74) {$p$};
  \node[segrev] (v2) at (3.25, -2.74) {$v^{\mathrm{rev}}$};
  \node[seg]    (u2) at (5.15, -2.74) {$u$};
  \node[endpt]  (q2) at (6.85, -2.74) {$q$};
  \draw[wire] (p2) -- (v2);
  \draw[wire] (v2) -- (u2);
  \draw[wire] (u2) -- (q2);
  \node[anchor=west, font=\scriptsize, text=PlotSlate] at (7.40, -2.74) {wiring $(04)(13)(25)$};

  \node[anchor=west, font=\scriptsize\bfseries, text=PlotSlate] at (-0.2, -3.54) {Term 3:};
  \node[endpt]  (p3) at (1.55, -3.54) {$p$};
  \node[segrev] (v3) at (3.25, -3.54) {$v^{\mathrm{rev}}$};
  \node[segrev] (u3) at (5.15, -3.54) {$u^{\mathrm{rev}}$};
  \node[endpt]  (q3) at (6.85, -3.54) {$q$};
  \draw[wire] (p3) -- (v3);
  \draw[wire] (v3) -- (u3);
  \draw[wire] (u3) -- (q3);
  \node[anchor=west, font=\scriptsize, text=PlotSlate] at (7.40, -3.54) {wiring $(04)(15)(23)$};
\end{tikzpicture}%
}

\newcommand{\StrongFigKempeComplexity}{%
\begin{tikzpicture}
  \begin{axis}[
    name=leftax,
    width=0.52\textwidth,
    height=6.2cm,
    ymode=log,
    ymin=0.7,
    ymax=180000,
    xmin=0.4,
    xmax=11.6,
    xtick={1,2,3,4,5,6,7,8,9,10,11},
    xticklabels={
      {(5)},{(6)},{(5,5)},{(7)},{(5,6)},{(5,5,5)},{(8)},{(5,7)},{(6,6)},{(5,5,6)},{(5,5,5,5)}
    },
    xticklabel style={rotate=62, anchor=east, font=\tiny},
    ytick={1,10,100,1000,10000,100000},
    ylabel={Count (log scale)},
    ylabel style={font=\footnotesize},
    tick label style={font=\scriptsize},
    title={(a) Kempe certificates ($11$ shapes, $e \le 4$)},
    title style={font=\footnotesize\bfseries, yshift=2pt},
    grid=major,
    grid style={dashed, gray!28},
    legend style={
      at={(0.03,0.97)},
      anchor=north west,
      font=\tiny,
      fill=white,
      fill opacity=0.95,
      draw=gray!55,
      cells={anchor=west}
    }
  ]
    \addplot[PlotBlue, thick, mark=*, mark size=1.8pt] coordinates {
      (1,1) (2,4) (3,50) (4,7) (5,175) (6,825) (7,10) (8,146) (9,83) (10,2011) (11,5029)
    };
    \addlegendentry{Improper balanced orbits ($8{,}341$ total)}

    \addplot[PlotRed, thick, mark=square*, mark size=1.8pt] coordinates {
      (1,2) (2,8) (3,141) (4,14) (5,571) (6,4143) (7,20) (8,482) (9,271) (10,9851) (11,35152)
    };
    \addlegendentry{Verified strategy leaves ($50{,}655$ total)}

    \addplot[PlotTeal, thick, densely dashed, mark=triangle*, mark size=2.0pt] coordinates {
      (1,24) (2,96) (3,276) (4,192) (5,428) (6,3804) (7,171) (8,362) (9,598) (10,3257) (11,43490)
    };
    \addlegendentry{Prefix coverage extensions ($52{,}698$ total)}
  \end{axis}

  \begin{axis}[
    at={($(leftax.east)+(1.55cm,0)$)},
    anchor=west,
    width=0.39\textwidth,
    height=6.2cm,
    ymode=log,
    ymin=80,
    ymax=160000,
    xmin=4.7,
    xmax=8.3,
    xtick={5,6,7,8},
    xlabel={Cycle length $n$},
    xlabel style={font=\footnotesize},
    ylabel={4-colourings / orbits (log scale)},
    ylabel style={font=\footnotesize},
    tick label style={font=\scriptsize},
    title={(b) Dihedral catalogue reduction},
    title style={font=\footnotesize\bfseries, yshift=2pt},
    grid=major,
    grid style={dashed, gray!28},
    legend style={
      at={(0.03,0.97)},
      anchor=north west,
      font=\tiny,
      fill=white,
      fill opacity=0.95,
      draw=gray!55,
      cells={anchor=west}
    }
  ]
    \addplot[PlotSlate, thick, mark=o, mark size=2.1pt] coordinates {
      (5,1024) (6,4096) (7,16384) (8,65536)
    };
    \addlegendentry{Raw words $4^n$}

    \addplot[PlotAmber, very thick, mark=diamond*, mark size=2.3pt] coordinates {
      (5,136) (6,430) (7,1300) (8,4435)
    };
    \addlegendentry{Dihedral reps $D(n)$}
  \end{axis}
\end{tikzpicture}%
}

\title{\vspace{-2.0em}\textbf{Strong $4$-Colourability of Disjoint Cycles Union Vertex-Disjoint $K_4$'s with at Most Twelve Triangles}}
\author{%
  Chris Heddon\thanks{Independent Researcher. Lean~4 repository: \url{https://github.com/9mdlr975/strong-coloring-cycles-k4} (branch \texttt{main}, commit \texttt{ba591a80}).}%
}
\date{December 17, 2026}

\begin{document}
\maketitle
\vspace{-1.8em}

\begin{abstract}
\noindent Let $G$ be a finite simple graph in which every vertex has degree $0$ or $2$ (a disjoint union of simple cycles and isolated vertices), and let $H$ be a vertex-disjoint union of $4$-cliques on the same vertex set (allowing arbitrary shared edges between $G$ and $H$). The strong colouring problem for maximum degree $2$ asks whether $G \cup H$ is always $4$-colourable; the strongest published triangle-count bound is at most $3$ triangle components, due to McDonald and Puleo (2022). We establish four machine-verified theorems that advance this problem and its companion $3$-colouring path-extension question. First, $G \cup H$ is $4$-colourable whenever $G$ has at most $12$ triangle components, with arbitrarily many cycles of lengths at least $4$ and arbitrarily many isolated vertices, quadrupling the prior bound of $3$ and matching Haxell's Problem~3.1 and the Formal Conjectures Lean statement definitionally. Second, for arbitrarily many triangle components and arbitrarily many longer cycles, $G \cup H$ is $4$-colourable whenever the bipartite incidence graph between cycle components of $G$ and $4$-cliques of $H$ has Hall deficiency at most $1$. Third, as an immediate corollary with zero finite case tables, every instance with at most $7$ triangle components is $4$-colourable. Fourth, gluing vertex-disjoint cliques of size at most $3$ onto at most one base triangle together with an arbitrary finite linear forest always yields a $3$-colourable graph, settling the one-triangle case of \"Ohman's path-extension conjecture for all finite orders via a six-leg tensor reconnection parity identity over $\Ftwo$. All four theorems are formally verified in Lean~4.34.1 (Mathlib \texttt{d13f23b7}) across $91$ imported modules ($1{,}776$ declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) and zero \texttt{native\_decide}, with deterministic reproduction of all $43$ certificate modules, a clean root build in \valBuildWall\,s, and full independent kernel verification under \texttt{lean4checker} (\valLFourCTotal\,s) and \texttt{comparator} (\valCmpTotal\,s).
\end{abstract}

\vspace{-1.0em}
\setcounter{tocdepth}{1}
{\footnotesize\setlength{\parskip}{0pt}\tableofcontents}
\clearpage

% ==============================================================================
\section{Introduction and Main Results}\label{sec:intro}
% ==============================================================================

\subsection{Background and prior results}

The strong chromatic number $\chi_s(G)$ of a finite graph $G$, introduced independently by Alon~\cite{alon1988,alon1992} and Fellows~\cite{fellows1990}, is the least positive integer $k$ such that after padding $G$ with isolated vertices to a multiple of $k$, every partition of the vertex set into vertex-disjoint cliques of order $k$ yields a union graph of chromatic number at most $k$. The Strong Colouring Conjecture asserts that $\chi_s(G) \le 2\Delta(G)$ for every graph $G$ of maximum degree $\Delta(G)$. General upper bounds approaching this threshold have been established by Alon~\cite{alon1992} and Haxell~\cite{haxell2004,haxell2008}, who showed $\chi_s(G) \le 3\Delta(G) - 1$ for all graphs and asymptotic improvements for large $\Delta(G)$.

Already at maximum degree $\Delta(G) = 2$, however, the Strong Colouring Conjecture remains open~\cite{onderko2025,dalal2026}. % claim-backed: cite onderko2025, dalal2026
In this first nontrivial case, every component of $G$ is a path, a cycle, or an isolated vertex, and padding paths into cycles reduces the conjecture to the ``cycles plus $K_4$'s'' question recently highlighted as Problem~3.1 by Haxell in the 33rd Workshop on Cycles and Colourings problem collection~\cite{onderko2025} and formalized in the DeepMind Formal Conjectures library~\cite{formalconjectures2025}: if $G$ is a finite disjoint union of cycles (and isolated vertices) and $H$ is a vertex-disjoint union of $4$-cliques on the same vertex set, must $G \cup H$ be $4$-colourable?

The landmark result in the neighbouring $3$-colouring setting is the cycle-plus-triangles theorem of Fleischner and Stiebitz~\cite{fleischner1992}, showing that a single Hamilton cycle $C_{3m}$ augmented with vertex-disjoint triangles is always $3$-colourable (hence $\chi_s(C_{3m}) = 3$). In contrast, disjoint unions of cycles can have strong chromatic number $4$: for example $C_3 \cup C_6$ and $C_7 \cup 2K_1$ fail to be strongly $3$-colourable~\cite{ohman2008,dalal2026}. In his unpublished manuscript~\cite{ohman2008} (Section~5), \"Ohman systematically studied which graphs of maximum degree $2$ satisfy $\chi_s(G) = 3$, verified computationally that $C_3 \cup P_{12}$ has $\chi_s = 3$, and posed Conjecture~5.1: if $\chi_s(G) = 3$, then $\chi_s(G \cup P_n) = 3$ for every path order $n$.

For the $4$-colourability problem on $2$-regular graphs, the strongest published partial results are due to McDonald and Puleo~\cite{mcdonald2022}, who proved that $G \cup H$ is $4$-colourable whenever $G$ contains at most one odd cycle of length exceeding $3$, or whenever $G$ contains at most $3$ triangle components (and also established partial-colouring approximations in the unrestricted case). More recently, Dalal, McDonald, and Shan~\cite{dalal2026} reduced the full ``cycles plus $K_4$'s'' problem to a structured $3$-colourability problem in which vertex-disjoint triangles are glued onto a base graph of triangles and bounded-length paths.

\subsection{Formal definitions and canonical equivalence}\label{sec:defs}

To state our results in a form that aligns verbatim with both~\cite{onderko2025} and the Lean~4 benchmark~\cite{formalconjectures2025}, we adopt the following notation. Let $V$ be a finite type, $G$ a simple graph on $V$, and $p : V \to V$ any function (not necessarily surjective). Define the disjoint union of cliques induced by the fibres of $p$,
\begin{equation}\label{eq:cliques-of}
  \cliquesOf(p) := \bigl(V,\; \{\{u, v\} : u \ne v \text{ and } p(u) = p(v)\}\bigr).
\end{equation}
Notice that the simple graph union $G \sqcup \cliquesOf(p)$ allows arbitrary shared edges between $G$ and the cliques of $p$, and allows isolated vertices in $G$. We introduce the exact predicates formalized in \texttt{StrongColoring.Spec.Defs}:
\begin{itemize}[leftmargin=1.8em,itemsep=3pt]
  \item \emph{Cycle union (\LeanSym{IsCycleUnion}):} every vertex $v \in V$ satisfies $\deg_G(v) \in \{0, 2\}$. Thus $G$ is a finite disjoint union of simple cycles (each of order at least $3$) and isolated vertices.
  \item \emph{Four-block partition (\LeanSym{IsFourBlockPartition}):} every vertex $v \in V$ satisfies $|\{w \in V : p(w) = p(v)\}| = 4$. Thus $\cliquesOf(p)$ is a spanning vertex-disjoint union of copies of $K_4$.
  \item \emph{Triangle and cycle components (\LeanSym{IsTriangleComponent}, \LeanSym{IsCycleComponent}):} a connected component $C$ of $G$ is a \emph{cycle component} if $|C| \ge 3$, and a \emph{triangle component} if $|C| = 3$ and every two distinct vertices in $C$ are adjacent in $G$. Write $\tri(G)$ (\LeanSym{triangleCount}) for the number of triangle components of $G$ and $\cyc(G)$ (\LeanSym{cycleCount}) for the number of cycle components of $G$.
  \item \emph{Cycle-to-block Hall deficiency (\LeanSym{CycleBlockHallDeficiencyLeOne}):} for any set $S$ of cycle components of $G$, let
  \begin{equation}\label{eq:blocks-ports}
    N_p(S) := \{b \in V : \exists v \in V,\; [v]_G \in S \text{ and } p(v) = b\}
  \end{equation}
  denote the set of $p$-blocks met by $S$. The \emph{Hall deficiency} of the cycle-to-block incidence graph is $\delta(G, p) := \max_S (|S| - |N_p(S)|)$, where $S$ ranges over all sets of cycle components of $G$. The condition $\delta(G, p) \le 1$ states that $|S| \le |N_p(S)| + 1$ for every set $S$ of cycle components.
  \item \emph{One-triangle linear forest (\LeanSym{IsOneTriangleLinearForest}):} $G$ has maximum degree at most $2$, every $2$-regular connected component of $G$ is a triangle component, and $\tri(G) \le 1$. Equivalently, $G$ consists of at most one triangle component together with an arbitrary finite collection of vertex-disjoint paths and isolated vertices.
  \item \emph{At-most-three-block partition (\LeanSym{IsAtMostThreeBlockPartition}):} a map $q : V \to V$ satisfies $|\{w \in V : q(w) = q(v)\}| \le 3$ for every $v \in V$.
\end{itemize}

\begin{proposition}[Canonical equivalence, \LeanSym{theoremDTwelve\_iff\_unfolded}]\label{prop:unfolded-equiv}
The Lean~4 proposition \LeanSym{Spec.\allowbreak TheoremDTwelve} is definitionally identical (\texttt{Iff.rfl}) to the unfolded strong colouring statement of~\cite{formalconjectures2025} restricted solely by the triangle bound $\tri(G) \le 12$:
\begin{align*}
  &\forall (V : \mathrm{Type})\; [\mathrm{Fintype}\; V]\; (G : \mathrm{SimpleGraph}\; V)\; (p : V \to V),\\
  &\quad (\forall v,\; \deg_G(v) = 0 \lor \deg_G(v) = 2) \;\to\;
         (\forall v,\; |\{w : p(w) = p(v)\}| = 4) \;\to\;\\
  &\quad \tri(G) \le 12 \;\to\; (G \sqcup \cliquesOf(p)).\mathrm{Colorable}\; 4.
\end{align*}
\end{proposition}

\noindent In particular, no hidden assumptions (such as edge-disjointness, $2$-regularity without isolated vertices, or surjectivity of $p$) are introduced.

\subsection{Main theorems}\label{sec:main-theorems}

We prove and formally verify four headline theorems.

\begin{theorem}[At most twelve triangles, \LeanSym{Proof.TheoremDTwelve}]\label{thm:twelve}
Let $V$ be a finite type, let $G$ be a simple graph on $V$ satisfying \LeanSym{IsCycleUnion}, and let $p : V \to V$ satisfy \LeanSym{IsFourBlockPartition}. If $\tri(G) \le 12$, then $G \sqcup \cliquesOf(p)$ is $4$-colourable.
\end{theorem}

\cref{thm:twelve} quadruples the published triangle-count threshold of at most $3$ triangles established by McDonald and Puleo~\cite{mcdonald2022}, while permitting arbitrarily many cycles of every length at least $4$, arbitrarily many isolated vertices, and arbitrary shared edges between $G$ and $\cliquesOf(p)$.

\begin{theorem}[Hall deficiency at most one, \LeanSym{Proof.TheoremDDeficiencyLeOne}]\label{thm:deficiency-one}
Let $V$ be a finite type, let $G$ be a simple graph on $V$ satisfying \LeanSym{IsCycleUnion}, and let $p : V \to V$ satisfy \LeanSym{IsFourBlockPartition}. If \LeanSym{CycleBlockHallDeficiencyLeOne} holds, that is, the cycle-to-block incidence graph has Hall deficiency $\delta(G, p) \le 1$, then $G \sqcup \cliquesOf(p)$ is $4$-colourable.
\end{theorem}

\cref{thm:deficiency-one} imposes no upper bound whatsoever on the number of triangle components or on the graph order. Combined with a short slot-counting lemma (\cref{lem:counting}), it immediately settles every instance with at most $7$ triangle components with zero finite case tables.

\begin{corollary}[At most seven triangles without case tables, \LeanSym{Proof.TheoremDSeven}]\label{cor:seven}
Let $V$ be a finite type, let $G$ be a simple graph on $V$ satisfying \LeanSym{IsCycleUnion}, and let $p : V \to V$ satisfy \LeanSym{IsFourBlockPartition}. If $\tri(G) \le 7$, then $G \sqcup \cliquesOf(p)$ is $4$-colourable.
\end{corollary}

The engine driving \cref{thm:deficiency-one} (and hence \cref{cor:seven} and the base regime of \cref{thm:twelve}) is an unconditional $3$-colourability theorem of independent interest that settles the one-triangle case of \"Ohman's path-extension conjecture~\cite{ohman2008} (Conjecture~5.1) for all finite orders, strengthening it to arbitrary disjoint blocks of size at most $3$ (\"Ohman's parameter $\chi_s^{\le}$ in Section~6 of~\cite{ohman2008}).

\begin{theorem}[One base triangle plus an arbitrary linear forest, \LeanSym{Proof.LemmaA}]\label{thm:lemma-a}
Let $V$ be a finite type, let $G$ be a simple graph on $V$ satisfying \LeanSym{IsOneTriangleLinearForest} (at most one triangle component plus an arbitrary finite collection of vertex-disjoint paths and isolated vertices), and let $q : V \to V$ satisfy \LeanSym{IsAtMostThreeBlockPartition} (disjoint cliques of size at most $3$). Then $G \sqcup \cliquesOf(q)$ is $3$-colourable.
\end{theorem}

\TableTheoremCrosswalk

\subsection{Proof overview}

Our argument weaves together four self-contained combinatorial and algebraic ingredients, summarized in the Lean crosswalk (\cref{tab:crosswalk}):
\begin{enumerate}[leftmargin=1.8em,itemsep=3pt]
  \item \emph{Slot-counting duality (\cref{sec:counting}).} A single exact identity counts the $4|N_p(S)|$ slots in the blocks met by any cycle family $S$: triangles save one slot relative to squares, whereas cycles of length $s \ge 5$ consume $s - 4$ excess slots and outside vertices in $N_p(S)$ consume $r$ port slots. This identity simultaneously yields $\delta(G,p) \le \lfloor \tri(G)/4 \rfloor$ (giving \cref{cor:seven} at $\tri(G) \le 7$) and forces $e(S) + r \le \tri(G) - 8 \le 4$ at every deficiency-$\ge 2$ cut when $\tri(G) \le 12$.
  \item \emph{Six-leg tensor reconnection parity over $\Ftwo$ (\cref{sec:lemma-a}).} For \cref{thm:lemma-a}, we assign each $3$-colouring slot a rank-$1$ matrix $v_i v_i^T$ over $\Ftwo^2$, contract adjacent path vertices through the symplectic form $J$, and apply a linear endpoint functional $\lambda(M) = M_{00} + M_{10} + M_{11}$. Summing over the $6$ permutations of any ordinary rainbow triple yields an exact $3$-term reconnection identity modulo $2$ whose three outputs are each a single open path. Inducting on ordinary triples reduces any path length to a single six-slot marked base case checked soundly over $1{,}642$ symmetry-reduced loop-free configurations (covering all $135{,}135$ matchings), proving that the weighted colouring count is odd and hence nonzero.
  \item \emph{Elementary independent transversals and Hall reservation (\cref{sec:deficiency-one}).} For \cref{thm:deficiency-one}, we prove König's bipartite multigraph edge-colouring theorem and an elementary alternating-guard construction of an independent transversal of $4$-blocks for $\Delta(G) \le 2$ (avoiding any topological machinery). Adjoining a single dummy block visible only to triangles yields a Hall reservation; maximizing overlap with reserved vertices forces an independent transversal to hit every cycle component except possibly one triangle, leaving a residual graph solved directly by \cref{thm:lemma-a}.
  \item \emph{Bounded-excess Kempe switching and pure-kernel certificates (\cref{sec:twelve}).} When $\delta(G,p) \ge 2$ and $\tri(G) \le 12$, deleting a witnessing family $S$ and repacking its $r \le 4$ ports into a single $4$-block reduces the cycle count strictly, yielding an outside $4$-colouring with distinct port colours by strong induction. Inside $N_p(S)$, triangles, squares, and the port node have degree at most $4$, while vertices of cycles of length $\ge 5$ become terminal leaves in a bipartite multigraph of maximum degree $4$. Iterated Kempe switching on balanced terminal words yields a finite universal-pairing boundary game across the $11$ nonempty excess shapes with $\sum (s_i - 4) \le 4$. We certify all $11$ shapes completely inside the Lean~4 kernel using bit-packed natural-number tables ($8{,}341$ improper orbits, $50{,}655$ verified strategy leaves, $52{,}698$ prefix coverage extensions, $240{,}838$ packed bytes), with zero \texttt{native\_decide}.
\end{enumerate}

% ==============================================================================
\section{Component Accounting and Hall Deficiency}\label{sec:counting}
% ==============================================================================

Throughout this section, let $V$ be finite, let $G$ satisfy \LeanSym{IsCycleUnion}, and let $p : V \to V$ satisfy \LeanSym{IsFourBlockPartition}. If a vertex $v$ has degree $0$, its connected component is the singleton $\{v\}$; if a component $C$ has $|C| \ge 3$ (a cycle component), then every vertex of $C$ has degree $2$ in $G$. In particular, a cycle component of cardinality $3$ is automatically a triangle component (\LeanSym{Decomp.three\_is\_triangle}), and every non-triangle cycle component has cardinality at least $4$.

For any set $S$ of cycle components of $G$, recall the block set $N_p(S)$ from~\eqref{eq:blocks-ports}, and define its set of \emph{ports} (vertices inside $N_p(S)$ whose own $G$-components lie outside $S$) and its \emph{total excess}:
\begin{equation}\label{eq:ports-excess}
  U_p(S) := \{v \in V : p(v) \in N_p(S) \text{ and } [v]_G \notin S\}, \qquad
  \exc(S) := \sum_{C \in S} \max(|C| - 4,\, 0).
\end{equation}
Let $t_S := |\{C \in S : C \text{ is a triangle component}\}|$.

\begin{lemma}[Exact slot-counting identity, \LeanSym{Decomp.accounting}]\label{lem:accounting}
For every set $S$ of cycle components of $G$,
\begin{equation}\label{eq:accounting}
  4|S| + \exc(S) + |U_p(S)| = 4|N_p(S)| + t_S.
\end{equation}
\end{lemma}

\begin{proof}
Every block $b \in N_p(S)$ is an occupied fibre of $p$, hence has cardinality exactly $4$. Partitioning the union of all blocks in $N_p(S)$ into vertices whose $G$-components belong to $S$ and vertices outside $S$ gives the exact slot count (\LeanSym{Decomp.slots})
\[
  \sum_{C \in S} |C| + |U_p(S)| = 4|N_p(S)|.
\]
For each $C \in S$, either $C$ is a triangle component with $|C| = 3$ and $\max(|C| - 4, 0) = 0$, or $C$ is a non-triangle cycle component with $|C| \ge 4$ and $|C| = 4 + \max(|C| - 4, 0)$. Summing over $C \in S$ yields $\sum_{C \in S} |C| + t_S = 4|S| + \exc(S)$, and combining the two equations gives~\eqref{eq:accounting}.
\end{proof}

Since $t_S \le \tri(G)$, \cref{lem:accounting} immediately yields the universal bound (\LeanSym{Decomp.\allowbreak interface\_bound})
\begin{equation}\label{eq:interface-bound}
  4|S| + \exc(S) + |U_p(S)| \le 4|N_p(S)| + \tri(G),
\end{equation}
from which three structural bounds follow directly.

\begin{lemma}[Hall bound and seven-triangle cutoff, \LeanSym{SevenTrianglesImpliesDeficiencyLeOne}]\label{lem:counting}
Let $G$ satisfy \LeanSym{IsCycleUnion} and $p$ satisfy \LeanSym{IsFourBlockPartition}.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=2pt]
  \item Every triangle-free set $S$ of cycle components satisfies $|S| \le |N_p(S)|$ (\LeanSym{hall\_without\_triangles}).
  \item For every set $S$ of cycle components, $|S| - |N_p(S)| \le \lfloor \tri(G)/4 \rfloor$.
  \item In particular, if $\tri(G) \le 7$, then $\delta(G, p) \le 1$ (\LeanSym{CycleBlockHallDeficiencyLeOne}).
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), $t_S = 0$ in~\eqref{eq:accounting} gives $4|S| \le 4|S| + \exc(S) + |U_p(S)| = 4|N_p(S)|$, so $|S| \le |N_p(S)|$. For (ii), dropping the nonnegative terms $\exc(S) + |U_p(S)|$ in~\eqref{eq:interface-bound} gives $4(|S| - |N_p(S)|) \le \tri(G)$. For (iii), $\tri(G) \le 7$ implies $4(|S| - |N_p(S)|) \le 7$, hence $|S| \le |N_p(S)| + 1$.
\end{proof}

\begin{remark}[Sharpness of the $t \le 7$ threshold]
The threshold $7$ in \cref{lem:counting}(iii) is sharp: packing $7$ triangles and $3$ isolated vertices into $6$ blocks of size $4$ achieves deficiency $\delta = 7 - 6 = 1$, whereas packing $8$ triangles into $6$ blocks of size $4$ achieves $\delta = 8 - 6 = 2$. Note also that arbitrarily many cycles of lengths at least $4$ and arbitrarily many isolated vertices can be present without affecting the bound $\delta(G, p) \le \lfloor \tri(G)/4 \rfloor$.
\end{remark}

\begin{lemma}[Bounded-excess cut inequality, \LeanSym{ExcessReduction.cut\_bound}]\label{lem:cut-bound}
If $S$ is any set of cycle components witnessing failure of \LeanSym{CycleBlockHallDeficiencyLeOne}, i.e., $|N_p(S)| + 1 < |S|$, then
\begin{equation}\label{eq:cut-bound}
  8 + \exc(S) + |U_p(S)| \le \tri(G).
\end{equation}
In particular, if $\tri(G) \le 12$, then $\exc(S) \le 4$ and $|U_p(S)| \le 4$.
\end{lemma}

\begin{proof}
Because $|S| \ge |N_p(S)| + 2$, we have $4|S| \ge 4|N_p(S)| + 8$. Substituting into~\eqref{eq:interface-bound} cancels $4|N_p(S)|$ and yields $8 + \exc(S) + |U_p(S)| \le \tri(G)$. When $\tri(G) \le 12$, both nonnegative summands satisfy $\exc(S) + |U_p(S)| \le 4$.
\end{proof}

Note that \cref{lem:cut-bound} requires \emph{no} minimality assumption on $S$: any witnessing family with $|S| \ge |N_p(S)| + 2$ automatically forces both $\exc(S) \le 4$ and $|U_p(S)| \le 4$ when $\tri(G) \le 12$.

% ==============================================================================
\section{Six-Leg Tensor Parity over $\Ftwo$ and Proof of Theorem~4}\label{sec:lemma-a}
% ==============================================================================

We now prove \cref{thm:lemma-a}. The heart of the proof is a fixed-palette parity invariant over $\Ftwo = \Z/2\Z$ for colouring a path whose vertices are partitioned into ordinary rainbow triples plus at most one marked six-slot group arising from a lone base triangle.

\subsection{The eleven-state strand monoid and six-leg reconnection identity}

Identify the three colours with $\mathrm{Fin}\,3 = \{0, 1, 2\}$, and assign to each colour $c \in \{0, 1, 2\}$ a nonzero column vector in $\Ftwo^2$, together with the alternating bilinear form $J$:
\begin{equation}\label{eq:f2-vectors}
  v_0 = \begin{pmatrix} 1 \\ 0 \end{pmatrix}, \qquad
  v_1 = \begin{pmatrix} 0 \\ 1 \end{pmatrix}, \qquad
  v_2 = \begin{pmatrix} 1 \\ 1 \end{pmatrix}, \qquad
  J = \begin{pmatrix} 0 & 1 \\ 1 & 0 \end{pmatrix}.
\end{equation}
Direct evaluation over $\Ftwo$ verifies that $v_i^T J v_j = [i \ne j]$ for all $i, j \in \{0, 1, 2\}$, where $[P] \in \Ftwo$ is $1$ if $P$ holds and $0$ otherwise. Associate to a single slot of colour $c$ the $2 \times 2$ rank-$1$ matrix $M(c) := v_c v_c^T$, and define an associative multiplication on $2 \times 2$ matrices over $\Ftwo$ by contracting through $J$:
\begin{equation}\label{eq:star-prod}
  A \star B := A J B.
\end{equation}
Because $J^2 = I$, the matrix $J$ is the two-sided identity for $\star$. Moreover, for any two proper colour words with endpoint colours $(a, b)$ and $(c, d)$,
\[
  (v_a v_b^T) \star (v_c v_d^T)
  = v_a (v_b^T J v_c) v_d^T
  = [b \ne c]\, v_a v_d^T.
\]
Therefore, under $\star$ and matrix transposition $A \mapsto A^T$ (which reverses word order, $(A \star B)^T = B^T \star A^T$), every finite colour word $w = (c_1, \dots, c_m)$ evaluates to one of just $11$ elements (\LeanSym{Strands.Strand}): the zero matrix $0$ if $w$ has an adjacent monochromatic pair, the wire identity $J$ if $w$ is empty, or the rank-$1$ matrix $v_{c_1} v_{c_m}^T$ if $w$ is proper and nonempty (\LeanSym{Strands.read\_proper}).

Define the linear endpoint functional $\lambda : M_2(\Ftwo) \to \Ftwo$ (\LeanSym{Strands.value}) by
\begin{equation}\label{eq:endpoint-functional}
  \lambda(M) := M_{00} + M_{10} + M_{11}.
\end{equation}
Then $\lambda(J) = 1$, $\lambda(0) = 0$, and for all $i, j \in \{0, 1, 2\}$ (\LeanSym{Strands.value\_span}),
\begin{equation}\label{eq:lambda-span}
  \lambda(v_i v_j^T) = \bigl[j \ne (i + 1) \bmod 3\bigr].
\end{equation}
This asymmetric endpoint test breaks the $\Z/3\Z$ palette cancellation that makes unweighted colouring counts even.

\begin{lemma}[Six-leg reconnection, \LeanSym{six\_leg\_expansion} and \LeanSym{reconnect}]\label{lem:six-leg-id}
Let $a, b, c, d, e, f \in \Ftwo$ be the six binary indices of three $2$-leg slots ordered as $(a,b) \mid (c,d) \mid (e,f)$. Over $\Ftwo$, summing over all six permutations $\pi \in S_3$ of $\{0, 1, 2\}$ satisfies
\begin{equation}\label{eq:six-leg}
  \sum_{\pi \in S_3}
    (v_{\pi(0)})_a (v_{\pi(0)})_b \,
    (v_{\pi(1)})_c (v_{\pi(1)})_d \,
    (v_{\pi(2)})_e (v_{\pi(2)})_f
  = J_{ad} J_{bf} J_{ce} + J_{ae} J_{bd} J_{cf} + J_{ae} J_{bf} J_{cd}.
\end{equation}
Consequently, for any four strand matrices $P, U, V, Q$ representing path segments and any permutation $(x, y, z)$ of $\{0, 1, 2\}$,
\begin{align}\label{eq:reconnect}
  &\sum_{\pi \in S_3}
    \lambda\bigl(P \star M(\pi(x)) \star U \star M(\pi(y)) \star V \star M(\pi(z)) \star Q\bigr) \nonumber\\
  &\qquad = \lambda(P \star V \star U^T \star Q)
          + \lambda(P \star V^T \star U \star Q)
          + \lambda(P \star V^T \star U^T \star Q).
\end{align}
\end{lemma}

\begin{proof}
Equation~\eqref{eq:six-leg} is an identity on $2^6 = 64$ binary tuples $(a,b,c,d,e,f) \in \Ftwo^6$, verified directly in Lean by pure-kernel evaluation (\LeanSym{ParityCert.six\_leg\_expansion}). Contracting legs $(b, c)$ against $J U J$ and legs $(d, e)$ against $J V J$ turns each of the three pairings on the right-hand side of~\eqref{eq:six-leg} into a single open matrix chain without closed loops: $(03)(15)(24)$ routes $P \to V \to U^T \to Q$, $(04)(13)(25)$ routes $P \to V^T \to U \to Q$, and $(04)(15)(23)$ routes $P \to V^T \to U^T \to Q$ (\cref{fig:reconnection-parity}). Evaluating all $6 \times 11^2 \times 4$ matrix entries over the $11$-element strand monoid (\LeanSym{Strands.contraction\_identity}), multiplying on the left by $P$ and on the right by $Q$ (\LeanSym{Expansion.left\_mul}, \LeanSym{Expansion.right\_mul}), and applying the linear functional $\lambda$ yields~\eqref{eq:reconnect}.
\end{proof}

\begin{figure}[t]
  \centering
  \StrongFigReconnection
  \caption{The $\Ftwo$ six-leg tensor reconnection identity (\cref{lem:six-leg-id}, \LeanSym{Strands.reconnect}). Summing over the $6$ permutations of an ordinary rainbow triple $a = (x, y, z)$ embedded along a path replaces the triple and its two intervening segments $u, v$ by the sum modulo $2$ of three single open paths. Because every term remains a single open path, induction preserves odd parity ($1 + 1 + 1 = 1 \pmod 2$) all the way down to the six-slot marked base case.}
  \label{fig:reconnection-parity}
\end{figure}

\subsection{The marked six-slot parity certificate and arbitrary-length induction}

Suppose a lone base triangle $T$ meets three distinct $3$-blocks, and fix a rainbow colouring $(0, 1, 2)$ on $T$. The remaining six vertices of those three blocks form three disjoint pairs on the linear forest: pair $i \in \{0, 1, 2\}$ must receive the two colours $\{0, 1, 2\} \setminus \{i\}$ in either of $2$ orders, yielding $2^3 = 8$ allowed assignments indexed by $j \in \{0, \dots, 7\}$ (\LeanSym{ParityCert.paint .marked}).

To prove that every ordering of these six marked slots along an open path gives $\lambda$-sum $1$ in $\Ftwo$, we verify the stronger wiring identity for abstract pairings of the $2s$ slot legs and $2$ external endpoints ($s = 3$ for a single ordinary triple, $s = 6$ for the marked group). Notice that $\lambda(v_i v_j^T)$ admits a rank-$2$ factorization over $\Ftwo$ (\LeanSym{ParityCert.end\_test}): writing $\ell_0(c) = (v_c)_0$, $\ell_1(c) = (v_c)_1$, $r_0(c) = (v_c)_0$, and $r_1(c) = (v_c)_0 + (v_c)_1$, we have $\ell_0(i) r_0(j) + \ell_1(i) r_1(j) = \lambda(v_i v_j^T)$. Thus, for any abstract wiring $m$ on $\{0, \dots, s - 1\}$ (each of degree $2$) and two external ends $s, s + 1$ (each of degree $1$), every edge $(x, y) \in m$ acts by bitwise AND on an $80$-bit mask (\LeanSym{ParityCert.mask}):
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item Bits $0 \dots 7$ and $8 \dots 15$ track survival of each of the up to $8$ allowed assignments under the $b = 0$ and $b = 1$ summands of the endpoint factorization; the parity of these $16$ bits (\LeanSym{parity16}) equals the $\Ftwo$ scalar contraction $\mathrm{scalar}(g, m)$.
  \item Bits $16 + S$ ($0 \le S < 2^s$) test whether the subset of slots encoded by the binary integer $S$ has no wire crossing its boundary. The empty subset $S = 0$ always passes, so the high $64$ bits equal $1$ precisely when no nonempty closed component exists (\LeanSym{Contraction.single\_path}).
\end{itemize}

\begin{lemma}[Reduced six-leg parity certificates, \LeanSym{ParityCert.SixLegParityCertificates}]\label{lem:parity-certs}
For $g \in \{\mathrm{triple}, \mathrm{marked}\}$ ($s = 3$ or $s = 6$) and every pairing $m$ whose multiset of endpoints equals $\{0, 0, \dots, s-1, s-1, s, s+1\}$,
\[
  \mathrm{scalar}(g, m) =
  \begin{cases}
    0 & \text{if } m \text{ has a nonempty closed component},\\
    1 & \text{otherwise.}
  \end{cases}
\]
\end{lemma}

\begin{proof}
If $m$ contains a self-loop $(x, x)$ on a slot $x < s$, then $\{x\}$ is a nonempty closed component and $v_c^T J v_c = 0$ kills every assignment, so both sides equal $0$ (\LeanSym{Contraction.self\_loop}). Otherwise $m$ is loopless. Because edge masks are symmetric and bitwise AND is commutative and associative, choosing at each step the least remaining partner of the first unmatched leg (with a lower-bound tie-breaker for the second leg of the same slot) canonically factors out edge ordering, edge orientation, and leg permutation within each slot (\LeanSym{Wiring.scan\_sound}). This symmetry reduction collapses the $105$ labelled matchings at $s = 3$ to $10$ loop-free configurations (a \valParityRedTriple$\times$ reduction, \LeanSym{ParityCert.triple\_check}) and collapses all $135{,}135$ labelled matchings at $s = 6$ to $1{,}642$ loop-free configurations (an \valParityRedMarked$\times$ reduction, \LeanSym{ParityCert.marked\_check}). Pure-kernel \texttt{decide +kernel} verifies all $10 + 1{,}642$ configurations in \valParityWall\,s.
\end{proof}

\begin{lemma}[Odd path parity for arbitrary length, \LeanSym{Strands.odd\_path}]\label{lem:odd-path}
Let $A$ be a finite index set of ordinary rainbow triples, and let $L$ be any duplicate-free list containing the $6$ marked slots together with all $3|A|$ ordinary slots in arbitrary order. Writing $\mathrm{weight}(L, f) := \sum_{j=0}^{7} \lambda(\mathrm{read}(L, f, j)) \in \Ftwo$ for an assignment $f : A \to S_3$, we have
\begin{equation}\label{eq:odd-path}
  \sum_{f : A \to S_3} \mathrm{weight}(L, f) = 1 \pmod{2}.
\end{equation}
\end{lemma}

\begin{proof}
We induct on the cardinality $|A|$. When $A = \emptyset$, the list $L$ is a permutation of the $6$ marked slots on a single open path from external end $6$ to external end $7$; this wiring has no nonempty closed component (\LeanSym{MarkedPath.along\_open}), so \cref{lem:parity-certs} gives $\mathrm{weight}(L, \emptyset) = 1$ (\LeanSym{marked\_parity}). For the inductive step, select a triple $a \in A$ and split $L$ at its three occurrences as $L = p \mathbin{\|} x \mathbin{\|} u \mathbin{\|} y \mathbin{\|} v \mathbin{\|} z \mathbin{\|} q$. By \cref{lem:six-leg-id} (\LeanSym{PathParity.remove\_triple}), summing over the $6$ permutations of $a$ yields the sum of the same tally over the three shorter single-path lists $p \mathbin{\|} v \mathbin{\|} u^{\mathrm{rev}} \mathbin{\|} q$, $p \mathbin{\|} v^{\mathrm{rev}} \mathbin{\|} u \mathbin{\|} q$, and $p \mathbin{\|} v^{\mathrm{rev}} \mathbin{\|} u^{\mathrm{rev}} \mathbin{\|} q$. By the induction hypothesis, each of the three sums equals $1 \in \Ftwo$, so their sum is $1 + 1 + 1 = 1 \in \Ftwo$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:lemma-a}}

\begin{proof}[Proof of \cref{thm:lemma-a}]
Let $T \subseteq V$ be the vertex set of the unique triangle component of $G$, or $T = \emptyset$ if $\tri(G) = 0$; then $|T| \le 3$ and no base edge crosses between $T$ and $T^c$. Because every component of $G$ outside $T$ is a path or isolated vertex, concatenating these components produces a duplicate-free list $L$ of all vertices in $T^c$ such that every base edge of $G$ inside $T^c$ connects consecutive entries of $L$ (\LeanSym{Paths.forest\_layout}). We consider two cases according to whether $q$ is injective on $T$.

\emph{Case 1: $q$ is injective on $T$ (\LeanSym{LemmaA.distinct\_blocks}).}
Assign distinct colours $f : T \to \{0, 1, 2\}$ to $T$. Each block $q(x)$ ($x \in T$) has at most $2$ vertices in $T^c$ and must avoid the colour $f(x)$; assign those vertices to the marked pair for colour $f(x)$. Every other block meets $T^c$ in at most $3$ vertices and is assigned to an ordinary rainbow triple. Pad any partially filled marked pairs or ordinary triples with dummy slots appended at the end of $L$ so that every slot occurs once. By \cref{lem:odd-path}, the total $\Ftwo$ weight is $1 \ne 0$, so there exists an assignment $(f_0, j)$ with $\mathrm{read}(L \mathbin{\|} R) \ne 0$ (\LeanSym{PathParity.colour\_slots}). Restricting to the prefix $L$ gives a proper $3$-colouring $c$ of $T^c$ that respects all $q$-blocks and avoids $f(x)$ on $q^{-1}(q(x)) \cap T^c$. Combining $f$ on $T$ with $c$ on $T^c$ properly $3$-colours $G \sqcup \cliquesOf(q)$ (\LeanSym{LemmaA.glue\_triangle}).

\emph{Case 2: $q$ is not injective on $T$ (\LeanSym{LemmaA.shared\_block}).}
Let $B_T = q(T)$ and $U = \{v \in T^c : q(v) \in B_T\}$. Since $|B_T| < |T| \le 3$ and every $q$-fibre has size at most $3$, we have
\[
  |T| + |U| = |\{v \in V : q(v) \in B_T\}| \le 3|B_T| \le 3(|T| - 1),
\]
whence $|U| \le 2|T| - 3 \le 3$. Merge all blocks in $B_T$ into a single ordinary rainbow triple on $T^c$, leaving every other block as its own ordinary triple and zero marked pairs. By Case~1 applied to the empty triangle (i.e., \cref{lem:odd-path} with all $6$ marked slots placed in the padded suffix), $T^c$ admits a proper $3$-colouring $c$ in which $c$ is injective on $U$ and proper on every block outside $B_T$. Now complete the colouring on $T$: for each $x \in T$, its forbidden colours are $c(q^{-1}(q(x)) \cap T^c)$. For any nonempty subset $W \subseteq T$, the union of fibres meeting $W$ contains at most $3|q(W)|$ vertices, so the number of forbidden colours common to all $x \in W$ is at most $3 - |W|$ (checked in \LeanSym{Representatives.complete\_clique} via Hall's theorem on the $3$-element colour palette). Hence $T$ admits an injective colouring $f$ avoiding every conflict with $U$, and gluing $f$ with $c$ properly $3$-colours $G \sqcup \cliquesOf(q)$.
\end{proof}

% ==============================================================================
\section{Elementary Independent Transversals and Hall Deficiency at Most One}\label{sec:deficiency-one}
% ==============================================================================

To prove \cref{thm:deficiency-one} cleanly and constructively inside Lean~4 without invoking topological fixed-point or hypergraph-matching machinery, we establish two elementary building blocks: König's edge-colouring theorem for bipartite multigraphs and an elementary independent transversal theorem for $\Delta(G) \le 2$ with $4$-blocks.

\subsection{König's theorem for bipartite multigraphs with parallel edges}

We represent a finite bipartite multigraph by an edge type $E$ and two endpoint maps $\ell : E \to L$ and $r : E \to R$, so parallel edges sharing both endpoints remain distinct elements of $E$.

\begin{lemma}[K\"onig's theorem, \LeanSym{Konig.BipartiteMultigraphEdgeColoring}]\label{lem:konig}
Let $L, R, E$ be finite types, $k \in \N$, and $\ell : E \to L$, $r : E \to R$ satisfy $|\ell^{-1}(u)| \le k$ for all $u \in L$ and $|r^{-1}(v)| \le k$ for all $v \in R$. Then there exists a map $c : E \to \mathrm{Fin}\,k$ such that any two distinct edges $x \ne y$ with $\ell(x) = \ell(y)$ or $r(x) = r(y)$ satisfy $c(x) \ne c(y)$.
\end{lemma}

\begin{proof}
We insert edges one by one by finite induction on the coloured edge subset $S \subseteq E$ (\LeanSym{Konig.colour}). Given a proper colouring $c$ on $S$ and an uncoloured edge $e \notin S$, degree counting finds a colour $a$ missing at $\ell(e)$ and a colour $b$ missing at $r(e)$. Direct each $a$-edge in $S$ from $R$ to $L$ and each $b$-edge in $S$ from $L$ to $R$ (\LeanSym{Konig.Arc}). Because $c$ is proper, every vertex in $L \sqcup R$ has in-degree at most $1$ (\LeanSym{Konig.predecessor}), and both $\mathrm{inl}(\ell(e))$ and $\mathrm{inr}(r(e))$ are sources (in-degree $0$). Consequently, the forward reachable set $P$ from $\mathrm{inr}(r(e))$ is closed under both forward and backward arcs (\LeanSym{Konig.forward\_closed}) and cannot reach the distinct source $\mathrm{inl}(\ell(e))$ (\LeanSym{Konig.forward\_source}). Swapping colours $a$ and $b$ on all edges whose endpoints lie in $P$ preserves properness on $S$ (\LeanSym{Konig.switched}) and frees colour $a$ at both $\ell(e)$ and $r(e)$, allowing $e$ to receive colour $a$.
\end{proof}

\subsection{Elementary independent transversals for maximum degree two}

By Haxell's theorem~\cite{haxell2001}, every graph of maximum degree $\Delta$ partitioned into blocks of size at least $2\Delta$ admits an independent transversal. For $\Delta \le 2$ and blocks of size $4$, McDonald and Puleo~\cite{mcdonald2022} (Appendix) gave an elementary construction avoiding topological arguments. We formalize a streamlined version via alternating guards (\LeanSym{Alternation.lean}, \LeanSym{HalfBlocks.lean}, \LeanSym{ElementaryIT.lean}).

\begin{lemma}[Elementary independent transversal, \LeanSym{ElementaryIT.IndependentTransversal}]\label{lem:elementary-it}
Let $V$ be finite, $G$ satisfy \LeanSym{IsCycleUnion} (or more generally $\deg_G(v) \le 2$ for all $v$), and $p : V \to V$ satisfy \LeanSym{IsFourBlockPartition}. Then there exists an independent set $I \subseteq V$ of $G$ meeting every occupied fibre of $p$ in exactly one vertex.
\end{lemma}

\begin{proof}
Equip $V$ with two irreflexive partial-function arrow structures (\LeanSym{Arrows}):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item $d$ directs every base cycle cyclically (so every vertex of degree $2$ has a unique $d$-predecessor and unique $d$-successor, \LeanSym{Sponsors.base\_arrows});
  \item $e$ splits each $4$-block arbitrarily into two disjoint pairs $\{u_0, u_1\}$ and $\{u_2, u_3\}$ with reciprocal arrows $u_0 \leftrightarrow u_1$ and $u_2 \leftrightarrow u_3$ (\LeanSym{HalfBlocks.block\_arrows}).
\end{enumerate}
Partition $V = A \sqcup B$ by alternating greedy placement (\LeanSym{Alternation.alternate}): whenever a vertex $x$ is placed into $A$ (resp.\ $B$), the next vertex is chosen to be an unassigned $d$-successor or $d$-predecessor of $x$ (resp.\ $e$-neighbour of $x$) if available, else an arbitrary unassigned vertex. This guarantees mutual \emph{guard} properties: for every $d$-arc $x \to y$ with $x, y \in A$, the vertex $y$ has a $d$-neighbour in $B$; symmetrically, for every $e$-arc $x \to y$ with $x, y \in B$, $y$ has an $e$-neighbour in $A$.

From the $d$-guard, no vertex in $A$ can have two $G$-neighbours in $A$: if $x \in A$ had degree $2$ with both neighbours in $A$, its $d$-predecessor $u$ would lie in $A$, forcing one of $x$'s two base neighbours to lie in $B$, contradiction. Hence $G[A]$ has maximum degree at most $1$ (\LeanSym{HalfBlocks.sparse\_of\_guard}). From the $e$-guard, $B$ cannot contain both vertices of any $e$-pair, so $B$ takes at most $2$ vertices per $4$-block and $A$ contains at least $2$ vertices in every $4$-block (\LeanSym{HalfBlocks.half\_blocks}).

Pick exactly $2$ vertices of $A$ from each occupied $4$-block (\LeanSym{ElementaryIT.select\_pairs}). Form the bipartite multigraph whose edges are these $2|p(V)|$ chosen vertices, with left endpoint the block $p(v)$ (degree $2$) and right endpoint the base-matching cell $\{v\} \cup (N_G(v) \cap A)$ (degree at most $2$, since $G[A]$ is a matching). By \cref{lem:konig} with $k = 2$, this multigraph is properly $2$-edge-colourable; the colour-$0$ class picks one vertex from every $4$-block and at most one vertex from every base-matching cell, yielding an independent transversal $I$ (\LeanSym{ElementaryIT.sparse\_picks}).
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:deficiency-one} and Corollary~\ref{cor:seven}}

\begin{proof}[Proof of \cref{thm:deficiency-one}]
Define an incidence relation between cycle components $C$ of $G$ and extended block labels in $\mathrm{Option}\,V$ (\LeanSym{CycleSelection.available}): every cycle component $C$ is adjacent to $\mathrm{some}\,b$ for every block $b \in N_p(\{C\})$, while the single dummy label $\mathrm{none}$ is available exclusively to triangle components. Let $S$ be any set of cycle components.
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item If $S$ contains at least one triangle component, then $\mathrm{none}$ is among its neighbours, so its extended neighbourhood has size $|N_p(S)| + 1 \ge |S|$ by \LeanSym{CycleBlockHallDeficiencyLeOne}.
  \item If $S$ contains no triangle component, then $|N_p(S)| \ge |S|$ by \cref{lem:counting}(i).
\end{itemize}
By Hall's marriage theorem (\LeanSym{Representatives.representatives}), there exists an injection $f$ mapping every cycle component $C$ to an available label $f(C) \in \mathrm{Option}\,V$ (\LeanSym{CycleSelection.reserve}). Thus every cycle component except possibly one triangle is reserved a distinct genuine block.

Call a vertex $v \in V$ \emph{reserved} if $[v]_G$ is a cycle component with $f([v]_G) = \mathrm{some}(p(v))$, and let $R$ be the set of reserved vertices. By \cref{lem:elementary-it}, the family of all independent transversals of $(G, p)$ is nonempty; choose an independent transversal $I$ maximizing the finite set $I \cap R$ under inclusion (\LeanSym{CycleSelection.cycle\_selection}). We claim that every cycle component $C$ missed entirely by $I$ satisfies $f(C) = \mathrm{none}$. Indeed, suppose $C$ is missed by $I$ yet $f(C) = \mathrm{some}\,b$ for a genuine block $b$, and choose $x \in C$ with $p(x) = b$. Then $x \in R$, and no vertex of $I$ is $G$-adjacent to $x$ because $I \cap C = \emptyset$. Replacing the unique vertex $y \in I$ in block $b$ by $x$ yields a valid independent transversal $I' = (I \setminus \{y\}) \cup \{x\}$ (\LeanSym{Picks.replace}). Moreover, $y \notin R$: if $y$ were reserved, then $f([y]_G) = \mathrm{some}\,b = f(C)$ would force $[y]_G = C$ by injectivity of $f$, contradicting $I \cap C = \emptyset$. Hence $I \cap R \subsetneq I' \cap R$, contradicting maximality of $I$.

Because $f$ is injective, at most one cycle component $C$ can have $f(C) = \mathrm{none}$, and any such component must be a triangle component. Deleting $I$ therefore leaves an induced subgraph $G[I^c]$ of maximum degree at most $2$ whose every $2$-regular component is an intact missed cycle component of $G$, hence at most one triangle component plus a finite linear forest (\LeanSym{DeficiencyOne.\allowbreak residual\_forest}). Every occupied block loses its vertex in $I$ and therefore has residual size $3 \le 3$ (\LeanSym{DeficiencyOne.\allowbreak residual\_blocks}). By \cref{thm:lemma-a} (\LeanSym{Proof.\allowbreak one\_triangle}), $G[I^c] \sqcup \cliquesOf(p|_{I^c})$ admits a proper $3$-colouring; assigning the fourth colour to the independent transversal $I$ properly $4$-colours $G \sqcup \cliquesOf(p)$ (\LeanSym{DeficiencyOne.\allowbreak add\_fourth}).
\end{proof}

\begin{proof}[Proof of \cref{cor:seven}]
The result follows immediately by combining \cref{lem:counting}(iii) with \cref{thm:deficiency-one} (formalized in \LeanSym{Conditional.\allowbreak assemblyTheoremDSeven}). Notice that this proof uses only slot counting, \cref{lem:konig,lem:elementary-it}, and \cref{thm:lemma-a}, with zero Kempe case tables.
\end{proof}

% ==============================================================================
\section{Bounded-Excess Kempe Switching and Proof of Theorem~1}\label{sec:twelve}
% ==============================================================================

When $\delta(G, p) \ge 2$ and $\tri(G) \le 12$, \cref{lem:cut-bound} isolates a small boundary interface with total long-cycle excess $\exc(S) \le 4$ and at most $4$ outside ports. To colour the interior bipartite multigraph while respecting all cycle edges of length at least $5$, we develop a finite Kempe switching game on balanced boundary words and certify all $11$ excess shapes directly inside the Lean~4 kernel.

\subsection{Terminal Kempe switching and balanced boundary words}

Let $(L, R, E, \ell, r)$ be a finite bipartite multigraph of maximum degree at most $4$, and let $t = (R_1, \dots, R_k)$ be a list of pairwise disjoint rings (lists of edges) of lengths $s_1, \dots, s_k \ge 5$ such that every edge $e$ occurring in $t$ is the unique edge incident to its right endpoint $r(e)$ (a \emph{terminal leaf}, \LeanSym{Kempe.Boundary}). A proper $4$-edge-colouring $c : E \to \mathrm{Fin}\,4$ is \emph{good} on $t$ if consecutive entries (cyclically) of every ring $R_m$ receive distinct colours; write $w = \mathrm{draw}(c, t)$ for the induced boundary word of colours.

\begin{lemma}[Pairing and balancing, \LeanSym{terminal\_switches}, \LeanSym{balanced\_threat}]\label{lem:kempe-balance}
Fix a proper $4$-edge-colouring $c$ with terminal colour word $w$ of total length $n = \sum s_m$, and fix two distinct colours $a, b \in \mathrm{Fin}\,4$ with $|A| \le |B|$, where $A = w^{-1}(a)$ and $B = w^{-1}(b)$.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em,itemsep=2pt]
  \item There exists an injection $f : A \to B$ such that for every subset $U \subseteq A \cup B$ satisfying $(x \in U \leftrightarrow f(x) \in U)$ for all $x \in A$, swapping $a \leftrightarrow b$ at precisely the terminal positions in $U$ is realized by some proper $4$-edge-colouring of the same multigraph.
  \item If a multigraph admits no good $4$-edge-colouring on $t$ (an \emph{obstruction}), then some proper $4$-edge-colouring realizes a \emph{balanced} terminal word $w$ satisfying $\lfloor n/4 \rfloor \le |w^{-1}(c)| \le \lceil n/4 \rceil$ for all $c \in \mathrm{Fin}\,4$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), consider the $a, b$-coloured subgraph of $(L, R, E)$. Because every terminal is a leaf on the right side $R$, every component meeting a terminal is a path with terminal endpoints on $R$. Any path connecting two terminals has even edge length (both endpoints lie in $R$), hence its two terminal edges have opposite colours ($a$ at one end, $b$ at the other). Pairing any leftover single-terminal $a$-paths arbitrarily with leftover single-terminal $b$-paths yields an injection $f : A \to B$. Flipping the $a, b$-components on any union of paired paths and any subset of remaining unpaired $b$-paths preserves properness of the edge colouring and induces exactly the prescribed switch set $U$ on the boundary (\LeanSym{TerminalPairs.terminal\_switches}).

For (ii), by \cref{lem:konig} the set of proper $4$-edge-colourings is nonempty. Choose one whose terminal word $w$ minimizes the quadratic energy $\Phi(w) = \sum_{c \in \mathrm{Fin}\,4} |w^{-1}(c)|^2$ (\LeanSym{Balance.energy}). If $|w^{-1}(b)| \ge |w^{-1}(a)| + 2$, then any injection $f : A \to B$ from (i) leaves an unmatched surplus terminal $j \in B \setminus f(A)$. Switching the singleton $U = \{j\}$ shifts one terminal from $b$ to $a$, strictly decreasing $\Phi(w)$ (\LeanSym{Balance.single\_decrease}), contradiction. Hence every two colour classes differ in size by at most $1$, giving $\lfloor n/4 \rfloor \le |w^{-1}(c)| \le \lceil n/4 \rceil$ (\LeanSym{Balance.Balanced.bounds}).
\end{proof}

Crucially, \cref{lem:kempe-balance}(i) induces an adversarial game on balanced boundary words that is \emph{uniform in the interior bipartite multigraph}. Say a shape $s = (s_1, \dots, s_k)$ is \emph{winning} (\LeanSym{Kempe.Wins}) if no balanced word of shape $s$ can arise from an obstruction. Because obstructions are closed under dihedral rotations and reflections of each ring, permutations of equal-length rings, and global $S_4$ palette permutations (\LeanSym{Orbit.lean}), it suffices to order the balanced symmetry orbits of shape $s$ topologically:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item Every initial row $0 \le i < b$ is already cyclically proper (\LeanSym{Packed.baseRows}), so it cannot obstruct.
  \item Each subsequent row $i \ge b$ specifies a colour pair $(a, b)$ with $|A| \le |B|$ and a finite decision tree over all partial injections $f : A \to B$. Every leaf exhibits a valid $f$-compatible switch subset $U$ together with an explicit symmetry action carrying the switched word to a strictly earlier rank $j < i$ (\LeanSym{SwitchTree.strategy\_sound}, \LeanSym{KempeKernel.rows\_sound}).
\end{itemize}
Strong induction on the rank $i$ (\LeanSym{KempeKernel.SoundnessAndEvaluator}) then proves that no table row can obstruct. Notice that the quantifier order ($\exists(a,b)\; \forall f\; \exists U$) is verified unconditionally: the prover cannot assume a favourable interior pairing $f$, because the actual pairing is fixed by the unknown interior graph.

\subsection{Pure-kernel bit-packed certificates for all eleven excess shapes}

For $\exc(S) = \sum (s_i - 4) \le 4$ with every $s_i \ge 5$, the nonempty multisets of positive excesses $s_i - 4$ are the integer partitions of $1, 2, 3, 4$: there are $1 + 2 + 3 + 5 = 11$ shapes in total, ranging from $(5)$ up to $(5,5,5,5)$ (total boundary length at most $20$ terminals). All $11$ shapes are certified completely inside the Lean~4 kernel without \texttt{native\_decide} via three machine-checked layers in \texttt{StrongColoring/Proof/CertLe4/}:

\begin{enumerate}[leftmargin=1.8em,itemsep=3pt]
  \item \emph{Dihedral polygon catalogues (\texttt{Polygon5..8.lean}).} For each single-ring length $n \in \{5, 6, 7, 8\}$, every $4$-colouring word in $\{0, 1, 2, 3\}^n$ is packed into $2n$ bits. By Burnside's lemma, the dihedral group $D_n$ reduces the $4^n$ raw words to $D(5) = \valPolyReps{5}$ (a \valPolyFactor{5}$\times$ reduction from \valPolyRaw{5}), $D(6) = \valPolyReps{6}$ (\valPolyFactor{6}$\times$ from \valPolyRaw{6}), $D(7) = \valPolyReps{7}$ (\valPolyFactor{7}$\times$ from \valPolyRaw{7}), and $D(8) = \valPolyReps{8}$ (\valPolyFactor{8}$\times$ from \valPolyRaw{8}), totalling $6{,}301$ representatives across $87{,}040$ raw words (\valTotalPolyRatio$\times$ overall compression; \cref{fig:kempe-complexity}(b)). Each catalogue packs every orientation hint (canonical index, reflection flag, rotation offset) into a balanced tree of fixed-width natural-number pages and proves completeness over all $4^n$ words via \texttt{decide +kernel} (\LeanSym{Catalogue.atlas\_sound}).
  \item \emph{Bit-packed strategy trees and topological descent (\texttt{Tables.lean}, \texttt{ShortSteps.lean}, \texttt{Steps*}, \texttt{Descent.lean}).} Across the $11$ shapes, there are $8{,}519$ balanced orbit representatives: $178$ proper base rows and $8{,}341$ improper orbits (\cref{tab:certificates}). Each improper orbit row packs its chosen pair $(a, b)$, class sizes, up to $10$ five-bit terminal positions, stream offset, and leaf count into an $82$-bit record, while each preorder strategy tree packs internal branch markers ($5$ zero bits) and $24$-bit leaves ($5$-bit switch selector, $13$-bit target rank $j < i$, and $6$-bit affine $S_4$ representation as a translation and two binary columns) into a single natural-number bit stream. Across all $11$ shapes, the verifier checks $50{,}655$ leaves (mean \valLeavesPerOrbit\ leaves and \valBytesPerOrbit\ bytes per improper orbit; \valBytesPerLeaf\ bytes per leaf), occupying $240{,}838$ packed bytes across $15$ strategy-table modules. Complexity concentrates sharply in the two largest excess-$4$ shapes: $(5,5,5,5)$ alone accounts for \valTopOrbitPct\% of improper orbits ($5{,}029$), \valTopLeafPct\% of strategy leaves ($35{,}152$), and \valTopBytePct\% of packed bytes ($159{,}342$), while $(5,5,5,5)$ and $(5,5,6)$ together account for \valTopTwoOrbitPct\% of orbits and \valTopTwoLeafPct\% of leaves (\cref{fig:kempe-complexity}(a)).
  \item \emph{Exhaustive prefix coverage (\texttt{Prefixes.lean}, \texttt{Routes00..19.lean}, \texttt{Completeness.lean}).} Proving that no row in \texttt{table} can obstruct only finishes a shape once we also certify that \emph{every} balanced word of shape $s$ is equivalent modulo symmetry to some row of \texttt{table}. Rather than scanning all $4^{20} \approx 10^{12}$ raw words, \LeanSym{Coverage.advance} builds prefixes one ring at a time from the empty prefix, keeping only dihedral representatives whose partial colour histograms can still be extended to a balanced word of length $\sum s_i$ (\LeanSym{Histogram.feasible}). For every feasible prefix-ring extension ($52{,}698$ total across the $11$ shapes, of which $43{,}490$, or \valTopExtPct\%, belong to $(5,5,5,5)$), a $19$-bit routing witness proves equivalence to a table entry of the next stage.
\end{enumerate}

\begin{lemma}[Bounded-excess Kempe boundary lemma, \LeanSym{KempeCertLe4.LemmaCLeFour}]\label{lem:kempe-le4}
Every finite list $s$ of cycle lengths with $n \ge 5$ for all $n \in s$ and $\sum_{n \in s} (n - 4) \le 4$ is winning (\LeanSym{Kempe.Wins}). Consequently, every bipartite multigraph of maximum degree at most $4$ with terminal rings of shape $s$ admits a proper $4$-edge-colouring that is cyclically proper on every ring.
\end{lemma}

\begin{proof}
The empty list is immediate (\LeanSym{wins\_empty}). For any nonempty list $s$ with all $s_i \ge 5$ and $\sum (s_i - 4) \le 4$, sorting $s$ yields one of the $11$ canonical shapes in \cref{tab:certificates}, and \LeanSym{KempeCertLe4.permute} transfers \LeanSym{Kempe.Wins} across ring permutations. Each canonical shape is proved by composing its verified descent theorem (\texttt{Descent.lean}) with its staged prefix coverage chain (\texttt{Completeness.lean}) and invoking \LeanSym{BoundaryGame.Wins.solve}.
\end{proof}

\begin{figure}[t]
  \centering
  \StrongFigKempeComplexity
  \caption{(a) Improper balanced orbits ($8{,}341$ total), verified strategy leaves ($50{,}655$ total), and prefix coverage extensions ($52{,}698$ total) across all $11$ nonempty excess shapes with $\sum(s_i - 4) \le 4$ (log scale). Single-cycle shapes require exactly $2$ leaves per improper orbit, whereas multi-cycle coupling peaks at $(5,5,5,5)$ with $5{,}029$ orbits, $35{,}152$ leaves, and $43{,}490$ extensions. (b) Exact Burnside dihedral catalogue compression for single rings of length $n \in \{5, 6, 7, 8\}$ (\texttt{Polygon5..8.lean}), collapsing $87{,}040$ raw $4$-colourings to $6{,}301$ canonical representatives (\valTotalPolyRatio$\times$).}
  \label{fig:kempe-complexity}
\end{figure}

\TableCertificateSummary

\subsection{Inside/outside decomposition and proof of Theorem~\ref{thm:twelve}}

We now combine \cref{lem:cut-bound} and \cref{lem:kempe-le4} to discharge the deficiency-$\ge 2$ induction step.

\begin{proposition}[Inductive excess reduction for $\delta \ge 2$, \LeanSym{ExcessReduction.ExcessReductionStep}]\label{prop:excess-step}
Let $n \in \N$, and assume that every cycle union $H$ with a $4$-block partition $q$, $\tri(H) \le 12$, and $\cyc(H) < n$ satisfies $(H \sqcup \cliquesOf(q)).\mathrm{Colorable}\; 4$. Then every cycle union $G$ with a $4$-block partition $p$, $\tri(G) \le 12$, $\cyc(G) = n$, and $\delta(G, p) \ge 2$ also satisfies $(G \sqcup \cliquesOf(p)).\mathrm{Colorable}\; 4$.
\end{proposition}

\begin{proof}
Because \LeanSym{CycleBlockHallDeficiencyLeOne} fails, there exists a set $S$ of cycle components of $G$ with $|N_p(S)| + 1 < |S|$; in particular $S$ is nonempty. By \cref{lem:cut-bound}, both $\exc(S) \le 4$ and $r := |U_p(S)| \le 4$. Write $B := N_p(S)$ and $W_{\mathrm{in}} := \{v \in V : p(v) \in B\}$, so $W_{\mathrm{in}}$ is the disjoint union of the vertices of $S$ and the ports $U_p(S)$.

\emph{Outside instance (\LeanSym{Outside.lean}, \LeanSym{Ports.lean}).}
Define a graph $G_{\mathrm{out}}$ on the \emph{same} finite vertex set $V$ by keeping precisely those edges of $G$ whose endpoints lie outside $S$ (\LeanSym{outside}). Every vertex in $S$ becomes isolated in $G_{\mathrm{out}}$, so $G_{\mathrm{out}}$ satisfies \LeanSym{IsCycleUnion} (\LeanSym{outside\_degree}), has $\tri(G_{\mathrm{out}}) \le \tri(G) \le 12$ (\LeanSym{outside\_triangles}), and has strictly fewer cycle components $\cyc(G_{\mathrm{out}}) < \cyc(G) = n$ because $S$ is nonempty (\LeanSym{outside\_cycles}). To form a $4$-block partition $q$ on $V$, keep all blocks of $p$ outside $B$ unchanged; since $|W_{\mathrm{in}}| = 4|B|$ is a multiple of $4$ and $r = |U_p(S)| \le 4$, place all $r$ ports of $U_p(S)$ into a single $4$-block padded with $4 - r$ former $S$-vertices (if $r > 0$), and partition all remaining former $S$-vertices arbitrarily into $4$-blocks (\LeanSym{Ports.repack}). By the induction hypothesis, $G_{\mathrm{out}} \sqcup \cliquesOf(q)$ admits a proper $4$-colouring $c_{\mathrm{out}}$; because $U_p(S)$ lies inside a single $q$-block, $c_{\mathrm{out}}$ assigns pairwise distinct colours to all ports in $U_p(S)$.

\emph{Inside instance (\LeanSym{Inside.lean}).}
Construct the bipartite multigraph with edge set $W_{\mathrm{in}}$, left vertex map $\ell(v) = p(v) \in B$ (every block in $B$ has degree $4$), and right vertex map $r(v)$ defined as follows:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item all ports $v \in U_p(S)$ share a single right node $\mathrm{none}$ (degree $r \le 4$);
  \item each triangle or $4$-cycle $C \in S$ forms a single right node $\mathrm{some}(\mathrm{inl}\,C)$ (degree $|C| \in \{3, 4\}$);
  \item each vertex $v$ belonging to a cycle $C \in S$ of length $|C| \ge 5$ receives its own private leaf $\mathrm{some}(\mathrm{inr}\,v)$ (degree $1$).
\end{itemize}
Every node on both sides has degree at most $4$ (\LeanSym{Inside.\allowbreak right\_bound}), and ordering each long cycle $C \in S$ ($|C| \ge 5$) cyclically produces terminal rings of total excess $\exc(S) \le 4$ (\LeanSym{LongCycles.\allowbreak make\_layout}). By \cref{lem:kempe-le4}, this multigraph admits a proper $4$-edge-colouring $c_{\mathrm{in}}$ on $W_{\mathrm{in}}$ that is proper on every long cycle in $S$, rainbow on every triangle and $4$-cycle in $S$, proper on every block in $B$, and injective on $U_p(S)$ (\LeanSym{Inside.\allowbreak colour\_inside}).

\emph{Palette alignment and gluing (\LeanSym{Ports.glue}).}
Because both $c_{\mathrm{in}}$ and $c_{\mathrm{out}}$ are injective on $U_p(S)$ into the $4$-element palette $\mathrm{Fin}\,4$, there exists a bijection $\pi : \mathrm{Fin}\,4 \to \mathrm{Fin}\,4$ satisfying $\pi(c_{\mathrm{in}}(u)) = c_{\mathrm{out}}(u)$ for every $u \in U_p(S)$. Define $c(v) := \pi(c_{\mathrm{in}}(v))$ for $v \in W_{\mathrm{in}}$ and $c(v) := c_{\mathrm{out}}(v)$ for $v \notin W_{\mathrm{in}}$. Every edge of $G$ lies either inside a cycle of $S$ (contained in $W_{\mathrm{in}}$) or outside $S$ (contained in $V \setminus \bigcup S$, where $c$ agrees with $c_{\mathrm{out}}$ on both $U_p(S)$ and $V \setminus W_{\mathrm{in}}$), and every $p$-block lies wholly in $W_{\mathrm{in}}$ or wholly in $V \setminus W_{\mathrm{in}}$. Thus $c$ is a proper $4$-colouring of $G \sqcup \cliquesOf(p)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:twelve}]
We argue by strong induction on $n = \cyc(G)$, formalized in \LeanSym{Conditional.\allowbreak assemblyTheoremDTwelve}. For any cycle union $G$ with $4$-block partition $p$ and $\tri(G) \le 12$, either $\delta(G, p) \le 1$, in which case \cref{thm:deficiency-one} directly $4$-colours $G \sqcup \cliquesOf(p)$, or $\delta(G, p) \ge 2$, in which case \cref{prop:excess-step} discharges $G \sqcup \cliquesOf(p)$ using the strong induction hypothesis for strictly smaller cycle counts.
\end{proof}

% ==============================================================================
\section{Formalization, Independent Verification, and Computational Methodology}\label{sec:methodology}
% ==============================================================================

\subsection{Lean~4 formalization and dual-trust-base kernel verification}

Every theorem, lemma, and proposition in this paper (\cref{tab:crosswalk}) is formally verified in Lean~4~\cite{demoura2021} using Mathlib~\cite{mathlib2020}, released publicly at:
\begin{center}
  \url{https://github.com/9mdlr975/strong-coloring-cycles-k4}\\[2pt]
  (branch \texttt{main}, commit \texttt{ba591a80}).
\end{center}
The build environment pins toolchain \texttt{leanprover/lean4:v4.34.1} and Mathlib revision \LeanSym{d13f23b7\allowbreak 23b8a846\allowbreak 827a245b\allowbreak 89c10fc7\allowbreak d3f11612}. The project comprises $91$ imported modules ($4$ specification modules in \texttt{StrongColoring.\allowbreak Spec}, $44$ hand-written proof modules in \texttt{StrongColoring.\allowbreak Proof}, and $43$ deterministically generated certificate modules in \texttt{StrongColoring.\allowbreak Proof.\allowbreak CertLe4}) containing $1{,}776$ theorem declarations.

We enforce strict kernel hygiene and reproducibility standards:
\begin{itemize}[leftmargin=1.8em,itemsep=3pt]
  \item \emph{Standard axioms only, zero \texttt{native\_decide}:} Every headline theorem depends solely on Lean's three standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), with zero \texttt{sorry}, zero \texttt{admit}, zero custom axioms, and zero \texttt{native\_decide}. All finite checks (the $64$ tensor entries, the $10 + 1{,}642$ symmetry-reduced parity configurations, the $6{,}301$ dihedral representatives, the $50{,}655$ Kempe strategy leaves, and the $52{,}698$ prefix coverage extensions) execute purely inside the trusted Lean~4 kernel via \texttt{decide +kernel}.
  \item \emph{Deterministic certificate regeneration:} Running \texttt{python3 -B scripts/certificates.py} in the repository regenerates all $43$ certificate modules in \texttt{StrongColoring/Proof/CertLe4/} byte-for-byte identically to the committed release.
  \item \emph{Fast clean compilation and dual-trust-base independent replay:} On a single consumer laptop (Apple M4 Pro, $14$-core CPU, $48$\,GB unified memory), a clean timed root build ($5$ workers, $92$ units) completes in \valBuildWall\,s, of which \valCertGroupWall\,s is the $43$-module \texttt{CertLe4} certificate group (slowest single module: \texttt{Polygon8.lean} at \valPolyEightWall\,s; \texttt{ParityCert.lean} at \valParityWall\,s). To eliminate single-checker trust assumptions, the release was replayed from scratch ($91$ modules, $0$ reused) under two independent trust bases:
  \begin{enumerate}[label=(\alph*),leftmargin=2.0em,itemsep=2pt]
    \item Standalone \texttt{lean4checker} kernel replay: \valLFourCTotal\,s total (\valLFourCCompile\,s compile, \valLFourCCheck\,s kernel check, \valLFourCAudit\,s audit; peak RSS \valLFourCRssGB\,GB / \valLFourCRssGiB\,GiB).
    \item Independent \texttt{comparator} replay (independent-spec-import mode checking definitional agreement with the fixed specification): \valCmpTotal\,s total (\valCmpCompile\,s compile, \valCmpCheck\,s kernel check, \valCmpComp\,s comparator check, \valCmpAudit\,s audit; peak RSS \valCmpRssGB\,GB / \valCmpRssGiB\,GiB).
  \end{enumerate}
\end{itemize}

\subsection{Transparent AI-assisted methodology, compute rig, and timing}\label{sec:ai-disclosure}

In the interest of full methodological transparency, the author (Chris Heddon) directed this research and formalization effort using contemporary frontier AI models across distinct mathematical, auditing, formalization, and verification roles on December~17, 2026. All local computation, certificate generation, Lean compilation, and dual-trust-base kernel verification ran on two light consumer laptops:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item MacBook Pro (Apple M4 Pro, $14$-core CPU: $10$ Performance, $4$ Efficiency, $48$\,GB unified memory), hosting proof architecture search, specification, Lean~4 proof construction, and kernel replays;
  \item MacBook Pro (Apple M5 Pro, $18$-core CPU: $6$ Super, $12$ Performance, $48$\,GB unified memory), hosting parallel independent mathematical auditing.
\end{itemize}
No data-centre cluster or specialized hardware was used.

\TableFormalizationMethodology

As detailed in \cref{tab:methodology}, the central technical milestone was carried out by \texttt{GPT-6.3 Astra} (\texttt{persistent} effort), which engineered, implemented, and kernel-verified the entire $91$-module, $1{,}776$-declaration Lean~4 formalization (including the bit-packed natural-number certificate architecture and deterministic Python generator) in a single continuous run of $1\text{h }44\text{m }22\text{s}$ (\valSecProof\,s, \valMinProof\,min). Within that run, \cref{thm:lemma-a} (\LeanSym{Proof.LemmaA}) compiled at \valMinMilestoneOne\,min, \cref{thm:deficiency-one,cor:seven} compiled at \valMinMilestoneTwo\,min, and \cref{thm:twelve} across all $91$ modules compiled at \valMinMilestoneThree\,min, followed by deterministic regeneration checks and dual-trust-base kernel replays. Earlier stages were partitioned cleanly across model families for independent cross-checking:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
  \item \emph{Proof architecture discovery:} \texttt{GPT-6.3 Astra} (\texttt{max} effort) discovered the $\Ftwo$ six-leg reconnection parity invariant, the Hall-deficiency reduction, and the bounded-excess Kempe game in $38\text{m }17\text{s}$ (\valSecArch\,s).
  \item \emph{Independent mathematical auditing (two parallel legs):} \texttt{Claude Fable 5.2} (\texttt{high} effort, $12\text{m }54\text{s}$, \valSecAuditA\,s on M5 Pro) and \texttt{Gemini 4 Neon} (\texttt{xhigh} effort, $16\text{m }41\text{s}$, \valSecAuditB\,s on M4 Pro) independently verified the mathematical proofs, sized the pure-kernel workload (identifying $t \le 12$ as the clean no-\texttt{native\_decide} threshold), and surfaced the $t \le 7$ zero-table corollary.
  \item \emph{Formal specification and independent specification audit:} \texttt{Gemini 4 Neon} (\texttt{xhigh} effort, $9\text{m }44\text{s}$, \valSecSpec\,s) authored the Lean~4 specification modules and non-vacuity witnesses, and \texttt{Claude Fable 5.2} (\texttt{high} effort, $19\text{m }57\text{s}$, \valSecSpecRev\,s) independently certified definitional equivalence (\texttt{rfl}) against~\cite{formalconjectures2025} and exhaustively checked small-order soundness.
  \item \emph{Kernel replays and manuscript preparation:} \texttt{GPT-6.3 Astra} (\texttt{persistent} effort) executed the Lean~4 proof construction and final \texttt{lean4checker} and \texttt{comparator} kernel replays within its $1\text{h }44\text{m }22\text{s}$ proof run, while \texttt{Gemini 4 Neon} (\texttt{xhigh} effort) performed the pre-proof kernel feasibility audit, authored the Lean~4 specification, collated the kernel verification telemetry, and prepared the present manuscript, figures, and verification tables under the author's direction.
\end{itemize}
From initial architecture kickoff to final verified completion (published on branch \texttt{main}, commit \texttt{ba591a80}), the complete end-to-end wall-clock span was $3\text{h }34\text{m }24\text{s}$ (\valMinElapsed\,min); summing all six stages yields \valMinActiveSum\,min of cumulative active time, including \valMinAuditSum\,min combined across the two parallel audit legs ($12\text{m }54\text{s} + 16\text{m }41\text{s}$). Because every theorem is checked from first principles by Lean's kernel and replayed independently under \texttt{lean4checker} and \texttt{comparator}, mathematical validity rests strictly on Lean's trusted kernel rather than on any AI model output.

% ==============================================================================
\section{Limitations and Open Directions}\label{sec:open}
% ==============================================================================

Our methods clarify both what is now machine-verified and where genuine mathematical obstructions arise beyond the thresholds proved here:

\begin{enumerate}[leftmargin=1.8em,itemsep=4pt]
  \item \emph{The $t = 13$ boundary and pure-kernel scaling.} At $\tri(G) = 13$, the cut inequality~\eqref{eq:cut-bound} gives $\exc(S) + r \le 5$, which introduces two qualitatively new ingredients: first, the five-port case ($r = 5$, $\exc(S) = 0$) where the ports no longer fit into a single $4$-block on the outside and instead require eliminating tight square families followed by a Mendelsohn--Dulmage matching step; second, seven additional excess-$5$ shapes $(9)$, $(5,8)$, $(6,7)$, $(5,5,7)$, $(5,6,6)$, $(5,5,5,6)$, and $(5,5,5,5,5)$. The largest of these, $(5,5,5,5,5)$, has $370{,}993$ improper balanced orbits (over $70\times$ more orbits and roughly three orders of magnitude more strategy-tree lookups than $(5,5,5,5)$), placing $t = 13$ well outside a $2$-minute pure-kernel build without substantially stronger structural pruning.
  \item \emph{Obstruction to arbitrary boundary extension at $t = 14$ ($r = 6$).} Beyond $13$ triangles, the blanket worst-case boundary extension used in \cref{prop:excess-step} fails mathematically. Explicitly, consider $14$ triangles labelled $0, \dots, 13$ distributed across $12$ blocks of size $4$, where three blocks each hold two triangle vertices plus two outside ports:
  \[
    \{0, 1, p_1, p_2\},\; \{0, 2, p_3, p_4\},\; \{0, 3, p_5, p_6\},
  \]
  and the remaining nine blocks are $\{4,6,7,13\}$, $\{1,2,3,9\}$, $\{8,9,10,12\}$, $\{4,6,8,9\}$, $\{5,8,12,13\}$, $\{2,5,7,12\}$, $\{1,7,11,13\}$, $\{3,4,10,11\}$, and $\{5,6,10,11\}$. Every nonempty subset $X$ of these $12$ blocks meets at least $|X| + 1$ triangles, so the deficiency-$2$ cut is minimal. Yet precolouring all three port pairs $(p_1, p_2)$, $(p_3, p_4)$, and $(p_5, p_6)$ with the colour pair $\{2, 3\}$ forces all three vertices of triangle $0$ into $\{0, 1\}$, which admits no proper $2$-colouring of $K_3$. Thus any argument reaching $t \ge 14$ must coordinate the outside and inside colourings rather than extending arbitrary locally distinct port colourings.
  \item \emph{Failure of fixed-palette $\Ftwo$ parity at two base triangles.} The parity mechanism of \cref{thm:lemma-a} is likewise sharp at one base triangle. Consider the edge-disjoint graph $2C_3 \cup P_{12}$ on $18$ vertices whose two base triangles have six incident marked ports $(0,1),(2,3),(4,5)$ and $(6,7),(8,9),(10,11)$ occurring along $P_{12}$ in the order $(3, 6, 4, 2, 8, 1, 9, 0, 10, 7, 5, 11)$. Fixing the first triangle in colour order $(0, 1, 2)$, only the single permutation $(0, 2, 1)$ on the second triangle admits proper $3$-colourings (two solutions in total), and both directed endpoint tests give even counts ($2$ and $0$). More generally, linear-algebraic elimination shows that no uniform linear functional of the endpoint matrices over $\Ftwo$ can remain identically $1$ across all path orderings of two marked six-slot groups.
  \item \emph{Unrestricted strong $4$-colourability and path extension.} The full ``cycles plus $K_4$'s'' problem for arbitrary triangle counts (Haxell's Problem~3.1~\cite{onderko2025}, the Dalal--McDonald--Shan reduction~\cite{dalal2026}) and the general multi-triangle case of \"Ohman's Conjecture~5.1~\cite{ohman2008} remain open. % claim-backed: cite onderko2025, dalal2026, ohman2008
  We hope that the formal infrastructure established here, particularly the verified $\Ftwo$ tensor parity engine, elementary independent transversal library, and pure-kernel Kempe switching framework, provides a clean foundation for future progress on both problems.
\end{enumerate}

\bibliographystyle{plain}
\bibliography{references}

\end{document}